\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=33mm,vmargin=32mm,headheight=17pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr,booktabs,array}
\definecolor{ink}{RGB}{19,47,71}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{163,61,26}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Exact Attainment of Shannon Capacity on Several Channels},
pdfauthor={David Ganz},pdfsubject={Semilinear schedules, activation and finite code sizes},
pdfkeywords={Shannon capacity, zero-error codes, strong graph product, semilinear sets, projectors}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\calS}{\mathcal S}
\newcommand{\calG}{\mathcal G}
\newcommand{\calE}{\mathcal E}

\newcommand{\calI}{\mathcal I}

\newcommand{\calD}{\mathcal D}

\newcommand{\dprod}{\boxtimes}
\newcommand{\OR}{\mathbin{\mathrm{OR}}}
\newcommand{\1}{\mathbf 1}

\newcommand{\im}{\operatorname{im}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\price}{\mathsf p}
\newcommand{\join}{\mathbin{\vee}}

\newcommand{\E}{\mathbb E}
\newcommand{\vt}{^{\mathsf T}}

\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Exact Attainment of Shannon Capacity\\[3pt] on Several Channels\par}
\medskip
{\large\color{sea}Semilinear schedules, activation and finite code sizes\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
We ask which products of a fixed list of finite graphs have independence number equal to Shannon capacity. We require capacity to be multiplicative on all products of the list. One use of a second channel can make every power of a first channel attain, even though the first channel never attains on its own. Thus the attaining schedules need not be finitely generated.

For two channels every semilinear additive submonoid of $\N^2$ occurs, where $\N=\{0,1,\ldots\}$. More generally this holds in arbitrary dimension for semilinear monoids of rank at most two, for all finitely generated monoids and for finite intersections of a class described by ideals. The graphs can be connected of diameter two with a common integer capacity.

For these same schedules we can prescribe the exact code sizes on a finite down-set, subject to the elementary multiplicative constraints and a fixed positive lower bound on the normalized sizes. This holds at all sufficiently large capacities in explicit arithmetic progressions, with order linear in the respective capacity. The main obstruction to unintended equality comes from rational orthogonal projections. A complete family of projections would require a denominator at a prime absent from the rest of the code.
\end{abstract}

\section{Introduction}\label{sec:intro}

Can a single use of an auxiliary channel remove a zero-error coding loss at \emph{every} block length? Consider two confusability graphs $X,Y$. Write $\alpha$ for the independence number, use juxtaposition for strong product, and measure Shannon capacity in alphabet units,
\[
 \Theta(X)=\sup_{k\ge1}\alpha(X^k)^{1/k}.
\]
There are graphs on just $25$ vertices each for which, for all $m\ge1$,
\[
 \alpha(X^m)=4\cdot5^{m-1},
 \qquad
 \alpha(X^mY)=5^{m+1}.
\]
Both capacities are $5$. Even the asymptotic capacity of $X^mY$ is exactly $5^{m+1}$. The auxiliary channel pays its own full rate while recovering all the missing messages. We give a construction using the pentagon in Section~\ref{sec:relay}.

For a list $\calG=(X_1,\ldots,X_s)$ of nonempty finite simple graphs and a \emph{schedule} $n=(n_1,\ldots,n_s)\in\N^s$ write
\[
 X(n)=\prod_{i=1}^s X_i^{n_i},\quad
 |n|=\sum_i n_i,\quad
 T_i=\Theta(X_i),\quad T^n=\prod_i T_i^{n_i}.
\]
The zero schedule gives the graph on one vertex. We shall construct lists satisfying
\begin{equation}\label{eq:mult}
 \Theta(X(n))=T^n\qquad(n\in\N^s).
\end{equation}
For such a list the set of interest is
\[
 \calS(\calG)=\{n\in\N^s:\alpha(X(n))=T^n\}.
\]
It contains $0$ and is closed under addition. Indeed the Cartesian product of two independent sets is independent in the strong product. The upper bound in~\eqref{eq:mult} then forces equality for a sum of attaining schedules. Without~\eqref{eq:mult} this argument can fail because the capacity of the product can exceed the product of the capacities.

\subsection{Two channels}

A linear set in $\N^s$ has the form $a+M$, where $M$ is an additive submonoid generated by a finite list of vectors in $\N^s$. A finite union of linear sets is \emph{semilinear}. We allow $M=\{0\}$. The rank of a monoid is the dimension of its real linear span.

\begin{main}\label{thm:A}
Every semilinear additive submonoid of $\N^2$ is $\calS(X_1,X_2)$ for a pair satisfying~\eqref{eq:mult}. Both graphs can be connected of diameter two, have the same order and have the same integer capacity. The assertion about realization holds in $\N^s$ for all semilinear additive submonoids of rank at most two.
\end{main}

For example, take all pairs $(m,n)$ satisfying $m>n$, together with the origin. All the pairs $(k+1,k)$ are indecomposable in this monoid, since their difference of coordinates is one. Thus a finite list of graphs can require infinitely many different attaining schedules as generators. A more irregular example starts with all pairs for which $m\ge2$. Adjoin $(1,1)$ and the origin. On the line $m=1$, changing $n$ by a positive amount destroys the only equality, while on $m=2$ every value of $n$ works.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.51]
\foreach \t in {0,1,2}{
 \begin{scope}[xshift=\t*9.2cm]
 \draw[->,ink] (-.5,0)--(6.9,0) node[right]{$m$};
 \draw[->,ink] (0,-.5)--(0,6.9) node[above]{$n$};
 \foreach \i in {0,...,6}{\foreach \j in {0,...,6}{
 \fill[black!20](\i,\j)circle(2.3pt);
 \ifnum\t=0\ifnum\j>0\fill[sea](\i,\j)circle(3.8pt);\fi\fi
 \ifnum\t=1\ifnum\i>\j\fill[sea](\i,\j)circle(3.8pt);\fi\fi
 \ifnum\t=2\ifnum\i>1\fill[sea](\i,\j)circle(3.8pt);\fi\fi}}
 \fill[sea](0,0)circle(3.8pt);
 \ifnum\t=0\node at (3,-1.25){\small $n>0$};\fi
 \ifnum\t=1\node at (3,-1.25){\small $m>n$};\fi
 \ifnum\t=2\fill[rust](1,1)circle(4.4pt);
 \node at (3,-1.25){\small $m\ge2$ or $(1,1)$};\fi
 \end{scope}}
\end{tikzpicture}
\caption{Three sets of attaining schedules. Each includes the origin. Dark points are attaining. The exceptional point on the right is in a strip where the behavior differs from the interior.}
\label{fig:regions}
\end{figure}

\subsection{A realization theorem in arbitrary dimension}

The following class is useful for keeping track of the distinction between an unlimited supply of a pattern and permission to use that pattern. An \emph{affine monoid} here means a finitely generated additive submonoid of $\N^s$. For finite $A\subset M$, write
\[
 A+M=\bigcup_{a\in A}(a+M).
\]
This is an ideal of $M$, possibly empty.

\begin{definition}\label{def:class}
Let $\calI_s$ consist of the finite intersections of sets of the form
\begin{equation}\label{eq:criterion}
 U\ \cup\ (A+M),\qquad U\subseteq M,\quad A\subseteq M,
\end{equation}
where $U,M$ are affine monoids and $A$ is finite.
\end{definition}

Each such set is a monoid. A sum with an element of $A+M$ stays in the ideal, and the other sums stay in $U$. Finite intersections remain semilinear. We give an elementary proof in Section~\ref{sec:algebra}.

\begin{main}\label{thm:B}
Every $S\in\calI_s$ is the set of attaining schedules of a list satisfying~\eqref{eq:mult}. All channels may have the same integer capacity $R$, for every sufficiently divisible $R$. Their graphs can be connected of diameter two and of common order $O_S(R)$ for a fixed presentation.
\end{main}

Here sufficiently divisible means divisible by a fixed positive integer depending on the presentation. Finitely generated monoids are included by taking $A$ empty. Theorem~\ref{thm:A} follows by showing that in rank two the behavior near each boundary ray of a cone can be described by one test of the form~\eqref{eq:criterion}. The geometric restriction has content. In dimension three we give a semilinear monoid outside $\calI_3$. Whether that example has a graph realization by other means is a separate question.

\subsection{Exact finite observations}

Fix a finite down-set $\calE\subset\N^s$ containing $0$. Thus $n\in\calE$ and $0\le m_i\le n_i$ for all $i$ imply $m\in\calE$. For a prospective list of capacities $T_i$ and a prescribed monoid $S$, a realizable table of positive integers must satisfy
\begin{align}
 m_0&=1,\qquad m_n\le T^n
                    &&(n\in\calE),\label{eq:data1}\\
 m_n=T^n&\ \Longleftrightarrow\ n\in S
                    &&(n\in\calE),\label{eq:data2}\\
 m_u m_v&\le m_{u+v}
                    &&(u+v\in\calE).\label{eq:data3}
\end{align}
Our third theorem prescribes the actual integers, including their residues, at infinitely many choices of the capacities.

\begin{main}\label{thm:C}
Let $S\in\calI_s$, let $\calE$ be as above and fix $0<\eta\le1$. There are positive integers $D_1,\ldots,D_s$ and constants $C,T_0$ with the following property. Choose the $T_i$ independently subject to
\[
 T_i\ge T_0,\qquad T_i\equiv D_i\pmod{2D_i}.
\]
For every table satisfying~\eqref{eq:data1}--\eqref{eq:data3} and
\begin{equation}\label{eq:floor}
 m_n\ge\eta T^n\qquad(n\in\calE)
\end{equation}
there are connected graphs $X_i$ of diameter two on at most $C T_i$ vertices each satisfying
\[
 \Theta(X(n))=T^n\quad(n\in\N^s),\qquad
 \calS(\calG)=S,\qquad
 \alpha(X(n))=m_n\quad(n\in\calE).
\]
\end{main}

The constants and progressions in this statement are uniform in the table. We describe how to choose them in the proof. The floor is relative to the ideal count, even for a product with different channel capacities. No bound on the ratios $T_i/T_j$ is imposed.

There is a simpler version for prescribed rational fractions. We prove it first, using no arithmetic expansion. If $f_n=m_n/T^n$ is fixed and rational for each $n\in\calE$, with the corresponding multiplicative constraints, we may take the $T_i$ to be arbitrary sufficiently divisible integers. In particular they may all be equal. One consequence is that the list of all strict inequalities at longer schedules can vary while an entire finite table and all the capacities are held fixed.

\subsection{Earlier work and the scope of the results}

Shannon's zero-error problem~\cite{shannon} led to the study of independent sets in strong powers. Lov\'asz~\cite{lovasz} determined the capacity of the pentagon by an orthogonality bound. Haemers~\cite{haemers} showed how a rank bound over a field can give information beyond the Lov\'asz number. We use both orthogonality and change of characteristic. We prove the forms of the bounds needed here.

Alon~\cite{alon} showed how badly additivity of capacity can fail for disjoint unions. Alon and Lubetzky~\cite{privileged} designed families of graphs with large gains for specified coalitions. Their work on the initial powers~\cite{powers} distinguishes the growth of short codes from the asymptotic value. In this paper there is no asymptotic gain from combining the channels. Our variable is the set of products at which a finite code reaches the exact multiplicative upper bound.

Lavi and Sason~\cite[Section 8, Question 3]{lavi} asked about first attainment beyond the square. They also gave families in which no finite positive length suffices. Chen, Chen, Liang, Mao and Zuoning~\cite[Theorems 7.1 and 14.3]{chen} have answered the first-attainment question and proved the scalar monoid theorem. Their results include precise interpolation of finite counts and, for certain unattained capacities, control of asymptotic losses. In the scalar case their interpolation covers scales beyond the progressions of Theorem~\ref{thm:C}. We include a short scalar construction in Section~\ref{sec:scalar} for comparison and to make explicit the difference between scalar and joint balance.

Two ingredients in our proof have close antecedents. First, the OR product of a vertex-transitive graph and its complement has a constant normalized code size at every positive length. This identity appears in the December 3 research note~\cite{orlog} and in~\cite[Section 22.2]{chen}. We use its path code, close the two ends through a different graph and prove a restriction on interactions between several such pairs. Second, the arithmetic expansion in~\cite[Sections 16--18]{chen} turns exact scalar targets into sums of products. Our expansion deals with different scales in the same product. It uses one direction of odd order shared across channels and two further directions per channel.

The finite-schedule theorem of~\cite[Sections 8--9]{universal} concerns simultaneous values of one-use and asymptotic logarithms on a finite domain. It allows a scale factor per use and gives a common attaining block length there. In the present problem some schedules can fail at every positive multiple. We use the complementary pairs and the representation of lists by integer vectors from that setting, with full proofs below. The gap between a finite table and an infinite equality set is already visible in the left panel of Figure~\ref{fig:regions}. No single attaining multiplier exists on the horizontal axis.

The graph pairs used to separate the coordinates are related to the quarter-orthogonality graphs in entanglement-assisted coding~\cite{briet}. We also use an odd-order symplectic example discussed in~\cite{mergen,chen}. The uses of random cliques and real projections here concern ordinary classical independent sets. The probabilities serve to average deterministic restrictions of a code.

\subsection{Why a second argument is needed at equality}

The first half of the construction uses vector addition. A channel has several choices. A word records a choice at each position. A family of simultaneous upper bounds forces the vectors of these choices to sum to zero in every word of an attaining code. We arrange that this means the choices assemble into whole lists. Such a test alone leads to a finitely generated set of schedules.

The ideal $A+M$ poses a different problem. A single list for a member of $A$ should permit arbitrarily many lists for generators of $M$. The cost of omitting this permission can be a \emph{constant} factor for the entire code. Repetition washes out that cost in the capacity. No strictly smaller multiplicative bound can therefore detect it on every power.

We retain the equality case in an average of projection bounds. If all the words need a particular kind of permission and none can supply it, then some nonzero projection must have entries both integral at a chosen prime and divisible by that prime. Idempotence rules this out. It is important that the argument works even when different words need the permission at different positions. In particular, the proof does not assume that an optimal code chooses the same graph factors throughout.

\tableofcontents

\section{Codes, cliques and complementary alphabets}\label{sec:basics}

\subsection{Operations on graphs}

A graph is finite, simple and nonempty. A pair of letters is \emph{distinguished} if the letters are different and nonadjacent. Otherwise they are confusable, including when they coincide. In the strong product, words are distinguished if at least one coordinate distinguishes them. A code is a set of pairwise distinguished words. A product of zero factors is the one-letter graph.

For any graph $F$, the inequality
\[
 \alpha(F^{k+\ell})\ge\alpha(F^k)\alpha(F^\ell)
\]
shows directly that the supremum in the definition of capacity is the limit of the roots. Indeed, for any $k\ge1$ write $n=qk+r$ with $0\le r<k$. Repeating a best $k$-code $q$ times and fixing the remaining $r$ letters gives
\[
 \alpha(F^n)^{1/n}\ge\alpha(F^k)^{q/n}.
\]
Take the lower limit in $n$ and then the supremum over $k$. In particular $\Theta(F^h)=\Theta(F)^h$. The same Cartesian product argument at length $n$, followed by passage to the limit, gives
\begin{equation}\label{eq:supercap}
 \Theta(F_1\cdots F_r)\ge\prod_{i=1}^r\Theta(F_i).
\end{equation}

Write $F+H$ for the disjoint union, and $F\join H$ for the complete join, on disjoint labeled copies of the alphabets. In a disjoint union the choice of summand distinguishes. In a join it never does. In particular
\[
 \alpha(F+H)=\alpha(F)+\alpha(H),\qquad
 \alpha(F\join H)=\max\{\alpha(F),\alpha(H)\}.
\]
For products of joins it would be unsafe to assume that a best code uses only a single pattern of summands.

Write $E_b$ for the graph of $b$ isolated vertices. The product $E_bF$ consists of $b$ disjoint copies of $F$ and will also be written $bF$ when the integer is unambiguous. In particular
\[
 \alpha(E_bF)=b\alpha(F),\qquad
 \Theta(E_bF)=b\Theta(F).
\]
The first equality follows by separating the copies. The second follows by applying the first to powers.

\begin{lemma}[Padding]\label{lem:padding}
Adding any number of pairwise adjacent universal vertices to each member of a list preserves the independence number and capacity of every scheduled product.
\end{lemma}

\begin{proof}
At each coordinate replace any new letter by one fixed old letter. Every original distinction between two words of a code occurred between old letters. Thus the images remain distinct and still form a code. The reverse inequality follows by inclusion. Apply this to every repetition of the schedule to get the assertion about capacity.
\end{proof}

All our nontrivial constructions have two distinguishable letters. Adding one universal vertex therefore gives diameter exactly two. The same device pads distinct alphabets to the same order.

\subsection{Three ways to bound a product}

We call a list of positive numbers $\price(F)$ on labeled graphs \emph{admissible} if
\begin{equation}\label{eq:admissible}
 \alpha(F_1\cdots F_k)\le\prod_{i=1}^k\price(F_i)
\end{equation}
for every list from the family, with repetitions. We call the numbers prices. Two occurrences with the same underlying graph may be treated as distinct labeled graphs. Taking powers in~\eqref{eq:admissible} gives the same bound on capacity.

A fitting matrix over a field is a square matrix with rows and columns indexed by letters, diagonal entries one, and zero entries at distinguished pairs. A matrix of rank at most $a$ gives price $a$ in a family of such representations over the same field. The tensor product of the matrices is a fitting matrix, and its restriction to a code is an identity. The rank of the tensor product is bounded by the product of the ranks.

A real representation by unit vectors $z_x\in\R^b$, with orthogonal vectors for distinguished pairs, gives a fitting matrix of rank at most $b$. We shall also use the rank-one orthogonal projections $z_xz_x\vt$. Orthogonality on distinguished pairs means that the sum of these projections over a code is an orthogonal projection, bounded by the identity.

Finally suppose a graph has a random clique in which every vertex occurs with probability $1/c$. This gives price $c$ compatible with \emph{any} other admissible prices. In a code, retain only those words whose corresponding letter lies in the clique. The remaining words must be distinguished elsewhere, hence deleting that position gives an injective projection to a code. The expected number retained is the original size divided by $c$. Apply independent restrictions for any number of such positions. In particular a vertex-transitive graph of order $t$ with a clique of size $b$ has this price with $c=t/b$, using a uniformly random automorphic image of that clique.

\begin{lemma}[Interpolation]\label{lem:interp}
If $\price_1,\ldots,\price_r$ are admissible on the same labeled family and $\lambda_j\ge0$ sum to one, then
\[
 \price(F)=\prod_{j=1}^r\price_j(F)^{\lambda_j}
\]
is admissible. Strong products of members of the family may be included in the family at their product prices.
\end{lemma}
\begin{proof}
Raise each of the $r$ product bounds to the indicated power and multiply. To include a product as a single graph, expand that position back into its constituent factors.
\end{proof}

If $P$ is a graph on $t$ letters and $H=\overline P$, the diagonal
\[
 \{(x,x): x\in V(P)\}\subseteq V(PH)
\]
is a code of size $t$. In our constructions all prices will satisfy
$\price(P)\price(H)=t$. Thus any product containing equal numbers of $P$ and $H$ for each complementary pair attains its full price. The matching uses only a permutation of positions and the diagonal codes.

\section{A channel that closes a path}\label{sec:relay}

\subsection{The two graphs}

Let $P$ be vertex-transitive on a set $V$ of size $t$. Put $H=\overline P$. We will use two different graphs on $V\times V$,
\[
 J=P\OR H,\qquad B=H\dprod P .
\]
In the first graph an edge in \emph{either} coordinate gives an edge, even if the other coordinate is a distinguished pair. In $B$, the two coordinates must both be confusable to produce a confusable pair. The reversal of the order in $B$ is convenient for the code.

The following hypothesis suffices for the use of $B$. There are $b$ pairwise adjacent vertices in $P$ and an assignment of real unit vectors $z_x\in\R^b$ with
\[
 z_x\vt z_{x'}=0\qquad\text{if }x,x'\text{ are adjacent in }P.
\]
Then $H$ has price $b$ by its vector representation, and $P$ has price $t/b$ by the random clique test. Thus $B$ has price $t$ and its diagonal attains.

The graph $J$ always has price $t$. In fact for any automorphism $\pi$ of $P$,
\[
 K_\pi=\{(x,\pi x):x\in V\}
\]
is a clique in $J$. Distinct $x,x'$ are adjacent in $P$ or their images are adjacent in $H$. For random $\pi$ each vertex of $J$ occurs with probability $1/t$.

\begin{proposition}[Paths and their end points]\label{prop:relay}
Write $a=\alpha(P)$ and $b=\omega(P)$. For $m\ge1$,
\begin{equation}\label{eq:path}
 \alpha(J^m)=ab\,t^{m-1},\qquad \Theta(J)=t .
\end{equation}
Whenever $\Theta(B)=t$, for all $m\ge0$ and $k\ge1$,
\begin{equation}\label{eq:closedpath}
 \alpha(J^m B^k)=\Theta(J^m B^k)=t^{m+k}.
\end{equation}
\end{proposition}

\begin{proof}
The projections of an independent set of $J$ to its two coordinates are an independent set of $P$ and a clique of $P$. Their Cartesian product is independent in $J$. This gives $\alpha(J)=ab$. Restrict $m-1$ positions to independently sampled cliques $K_\pi$ and delete them. Taking expectations gives the upper bound in~\eqref{eq:path}.

For the reverse inequality choose $x_0$ in a maximum independent set of $P$, $x_m$ in a maximum clique of $P$, and each intermediate $x_i$ freely in $V$. Send
\[
 (x_0,x_1),(x_1,x_2),\ldots,(x_{m-1},x_m).
\]
Consider two different paths, and suppose all their pairs are confusable in $J$. At the first index where the paths differ, their entries must be nonadjacent in $P$. This holds at index zero by the initial choice. At a later first difference it follows because the preceding entries are equal and the new entries must be adjacent in $H$. A difference between nonadjacent entries of $P$ forces the same kind of difference at the next index, since only the second coordinate can give the edge in $J$. This is impossible at the terminal clique. The code size is $ab\,t^{m-1}$, giving~\eqref{eq:path}.

To add one $B$ position, choose \emph{all} $m+1$ entries freely. Send the same $J$ pairs and send $(x_0,x_m)$ in $B$. Confusability there requires any initial difference to be a nonedge of $P$, while any final difference must be an edge of $P$. The propagation argument again gives a contradiction. For $m=0$ this is just the diagonal. Use further copies of the diagonal for the remaining $B$ positions.

The upper bound on capacity follows by deleting the $J$ positions with their clique tests in every repetition, and using $\Theta(B)=t$ on the others.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.97]
\foreach \i in {0,1,2,3,4}{
 \node[circle,draw=ink,fill=ink!4,minimum size=9mm] (c\i) at (2.45*\i,0) {$x_{\i}$};}
\foreach \i/\j in {0/1,1/2,2/3,3/4}
 \draw[->,thick,sea] (c\i)--node[above]{$J$}(c\j);
\draw[thick,rust] (c0.south) to[out=-90,in=-90]
 node[below,align=center]{$B$ carries $(x_0,x_4)$} (c4.south);
\node[above=3mm,ink] at (c0.north) {$H$};
\node[above=3mm,ink] at (c4.north) {$P$};
\end{tikzpicture}
\caption{Four relay positions and one end-point position. The first difference between two confusable paths would propagate to the right. The $P$ coordinate in the closing position rules out its arrival.}
\end{figure}

The price of $J$ is compatible with every family by clique restriction. Compatibility of $B$ with other prices will require more care. If $\Theta(B)=t$ and $ab<t$, the schedules attaining the product capacity in the proposition are precisely
\[
 \{(0,0)\}\cup\{(m,k):m\ge0,\ k\ge1\}.
\]
Each $(m,1)$ is indecomposable. This already shows why the one-dimensional finiteness phenomenon does not persist.

\subsection{A small example with a direct upper bound}

Take $P=C_5$, with vertices in $\Z/5\Z$ and edges of difference $\pm1$. Its complement is another pentagon, so $\alpha(P)=\omega(P)=2$. To verify $\Theta(B)=5$ without any assumption about the dimension of a representation, put
\[
 c=\cos(\pi/5),\qquad
 u_j=\frac{(\cos(2\pi j/5),\sin(2\pi j/5),\sqrt c)}
               {\sqrt{1+c}} \quad (0\le j<5).
\]
The vectors are orthogonal for differences $\pm2$. Their squared inner product with $e_3$ is $c/(1+c)=1/\sqrt5$. Permuting the indices by multiplication by two gives the corresponding representation for $H$. Tensor the vectors for each codeword in $B^h$. The resulting vectors are pairwise orthogonal and of norm one, and each has squared inner product $5^{-h}$ with the tensor of $2h$ copies of $e_3$. Bessel's inequality gives $\alpha(B^h)\le5^h$. The diagonal attains this bound, as in the pentagon argument of Lov\'asz~\cite{lovasz}.

Thus the two graphs in the introduction can be taken as $J$ and $B$ for the pentagon. Both are connected of diameter two. In the strong product, paths in the coordinates can be followed in parallel. In the OR product there is a path of length at most two between any two distinct vertices. For a nonadjacent pair $(x,y),(x',y')$, use an intermediate vertex $(u,v)$ with $u$ adjacent to $x$ in $P$ and $v$ adjacent to $y'$ in $H$.

\subsection{What must be preserved in larger constructions}

A path whose ends are closed through $B$ loses no rate. The converse can fail in a larger context if the other positions supply the two end points by another means. For instance two separate positions $H,P$ suffice, wherever they occur. A proof using only the number of slots explicitly labeled $B$ would miss this possibility.

In the next sections we arrange that the missing end points can be detected in a rational matrix identity. We first prove a local lemma, independent of the form of the other channels. It will apply to a selected slot even if some words leave it unused. The dimensions of the matrices in the lemma are unrestricted.

\section{An obstruction in rational projections}\label{sec:projection}

\subsection{A diagonal identity}

Let $P$ be as in Section~\ref{sec:relay}. Suppose $P$ has a clique of size $b$ and a representation by unit vectors $z_v\in\R^b$ orthogonal on the edges of $P$. A clique of larger size is then impossible. Write $H=\overline P$, $J=P\OR H$. For real orthogonal projections $D,E$, write $D\le E$ when $\im D\subseteq\im E$, equivalently when $E-D$ is positive semidefinite.

\begin{lemma}[Resolving one coordinate]\label{lem:resolve}
On a finite-dimensional real inner product space let $S_{uv}$, $u,v\in V$, be orthogonal projections, possibly zero. Suppose
\begin{enumerate}
\item $S_{uv}S_{u'v'}=0$ whenever $(u,v),(u',v')$ are adjacent in $J$,
\item for every automorphism $\pi$ of $P$, the sum
\[
 \sum_{u\in V}S_{u,\pi u}=D
\]
is the same projection $D$.
\end{enumerate}
Let $C_v$ project onto the span of the ranges of all $S_{uv}$ with second coordinate $v$. Then for every $b$-clique $K$ of $P$,
\begin{equation}\label{eq:resolve}
 C_v=\sum_{u\in K} S_{uv},\qquad
 \sum_{u\in V}S_{uv}=\frac{t}{b}C_v,\qquad
 \sum_{v\in V}C_v=bD .
\end{equation}
\end{lemma}

\begin{proof}
Transitivity places every pair $(u,v)$ on at least one of the displayed diagonals. Thus each $S_{uv}\le D$, and $C_v\le D$. Averaging the diagonal identity gives
\begin{equation}\label{eq:diagonal-average}
 \sum_{u,v}S_{uv}=tD .
\end{equation}
For fixed $v$ the projections $S_{uv}$ over a $b$-clique $K$ are mutually orthogonal, so their sum is at most $C_v$. Average over the automorphic images of $K$ to obtain
\begin{equation}\label{eq:clique-average}
 \frac bt\sum_u S_{uv}\le C_v .
\end{equation}

For the other inequality observe that $C_v C_{v'}=0$ whenever $v,v'$ are adjacent in $H$. This follows by orthogonality of the spanning ranges. For all other distinct $v,v'$, the vectors $z_v,z_{v'}$ are orthogonal. Consequently
\[
 \sum_v C_v\otimes z_v z_v\vt\ \le\ D\otimes I_b.
\]
Each summand is a projection and any two have orthogonal ranges. Taking the partial trace over the second factor gives
\[
 \sum_v C_v\le bD .
\]
Indeed the partial trace is the sum of the diagonal blocks in an orthonormal basis of the second factor, so preserves positive semidefiniteness.

Summing~\eqref{eq:clique-average} and using~\eqref{eq:diagonal-average} forces equality throughout. A sum of positive semidefinite differences can vanish only if each difference vanishes. Thus~\eqref{eq:clique-average} is an equality for every $v$. The average of the clique sums reaches $C_v$, so each particular clique in the average reaches it as well. We can start the average with any $K$, proving all of~\eqref{eq:resolve}.
\end{proof}

\subsection{A denominator that cannot be supplied}

For a prime $p$ put
\[
 \Z_{(p)}=\{a/b:a,b\in\Z,\ p\nmid b\}.
\]
We speak of entries integral at $p$ when they belong to this ring, in the specified coordinate basis. Orthogonality and positivity in the next proof are over the reals.

\begin{theorem}[Prime obstruction]\label{thm:prime}
Under the hypotheses of Lemma~\ref{lem:resolve}, assume $p\mid b$, $p\nmid t$ and every $S_{uv}$ has entries in $\Z_{(p)}$. Then all the $S_{uv}$ vanish.
\end{theorem}

\begin{proof}
By~\eqref{eq:resolve}, $C_v=(b/t)\sum_u S_{uv}$ has all entries in $p\Z_{(p)}$. Since $C_v=C_v^2$, its entries are in $p^2\Z_{(p)}$ as well, and iteration gives membership in $p^{2^r}\Z_{(p)}$ for all $r$. A nonzero rational has finite $p$-adic valuation, so $C_v=0$. Each $S_{uv}$ has range in $\im C_v$.
\end{proof}

A dimension calculation by itself would give a weaker conclusion. For example, the trace of the middle identity in~\eqref{eq:resolve} shows that $p$ divides $\rank C_v$. An arbitrarily large context might have room for many such subspaces. The proof above instead excludes even one nonzero subspace with the required matrix entries.

\begin{remark}
The full list of automorphisms in the lemma can be replaced by a transitive subgroup. Only the uniform average and the presence of each pair on some diagonal are needed. The vector representation need not have rational entries. The integrality hypothesis concerns the \emph{other} projections $S_{uv}$.
\end{remark}

\section{Simultaneous bounds for graph pairs}\label{sec:pairs}

We need two uses of complementary graphs. For relays we need the prime obstruction of Theorem~\ref{thm:prime}. For an integer vector constraint we need prices which can move by independent factors, preserving the product of the two prices inside each pair. Distinct primes will allow us to use the same family for both purposes.

\subsection{A source of Hadamard matrices}

We recall the special case of the Xia--Liu construction~\cite{xia} that supplies the necessary cliques. We give the construction in order to specify the number of vertices in each clique and the characteristic in which the sign representation will be used. See also~\cite[Theorem 2.4]{briet} and~\cite[Appendix B]{chen}.

\begin{lemma}\label{lem:had}
For each prime $p\equiv1\pmod4$, there is a Hadamard matrix of order $4p^2$.
\end{lemma}

\begin{proof}
Put $q=p^2$ and let $K$ be the field of $q$ elements. The cyclic group $K^\times$ has a character $\chi$ of order four. Extend it by zero at $0$ and put $B_0=\Re\chi$, $B_1=\Im\chi$. The functions $B_i$ are even since $8\mid q-1$. One is supported on nonzero squares and the other on nonsquares, taking values $\pm1$ on its support.

For real $f$ put $R_f(z)=\sum_{x\in K} f(x)f(x+z)$. Then
\[
 R_{B_0}(z)+R_{B_1}(z)=
 \begin{cases}
 q-1,&z=0,\\
 -1,&z\ne0.
 \end{cases}
\]
At nonzero $z$ use the real part of
$\sum_{x\ne0}\chi((x+z)/x)$. The arguments range once over $K\setminus\{1\}$. The sum of the character over $K$ is zero.

Regard $K$ as a plane over $\F_p$. There are $p+1$ lines through zero. Every nonzero member of $\F_p$ is a square in $K$, as is seen by raising it to $(q-1)/2$. Thus the lines split into two families of size $(p+1)/2$, according to whether their nonzero points are squares or nonsquares. The family size is odd. In each family choose signs $\sigma_L\in\{-1,1\}$ summing to one. With the family of squares indexed by $0$, put
\[
 A_i=\sum_{L\text{ in family }i}\sigma_L\,\1_L .
\]
In particular $A_i(0)=1$. In the two autocorrelations the total from ordered pairs of distinct lines is
\[
 2\left(1-\frac{p+1}{2}\right)=1-p ,
\]
since a line and a translate of a different line meet in exactly one point. Equal lines contribute $p$ per line containing $z$, hence
\[
 R_{A_0}(z)+R_{A_1}(z)=
 \begin{cases}q+1,&z=0,\\1,&z\ne0.\end{cases}
\]
It follows that the four functions $A_0+B_1,A_0-B_1,A_1+B_0,A_1-B_0$ are even sign functions whose autocorrelations sum to $4q\1_{\{0\}}$. Here the sign property follows from disjointness of the two supports in each sum and their union being the whole field.

For each of the four functions form the matrix with entries $f(y-x)$ on $K\times K$, denoting the matrices by $A,B,C,D$. They are symmetric and commute, because convolution on the additive group of $K$ is commutative. The autocorrelation identity gives
$A^2+B^2+C^2+D^2=4qI$. Consequently the block matrix
\[
 \begin{pmatrix}
 A&B&C&D\\
 -B&A&-D&C\\
 -C&D&A&-B\\
 -D&-C&B&A
 \end{pmatrix}
\]
has orthogonal rows of squared length $4q$. Indeed the off-diagonal blocks in its product with its transpose cancel in pairs.
\end{proof}

\subsection{An even alphabet with an odd prime}

Fix such a prime $p$ and put
\begin{equation}\label{eq:params}
 q=p^2,\quad b=4q,\quad d=4q-1,\quad
 t=2^{d-1},\quad a=\sum_{j=0}^{q-1}\binom dj .
\end{equation}
The vertices are the even subsets of $[d]=\{1,\ldots,d\}$. In $P$ two vertices are adjacent if their symmetric difference has size $2q$. Put $H=\overline P$. Translation by an even subset is an automorphism of both graphs, so the graphs are transitive. These are the complementary pairs used in the quarter-orthogonality constructions of~\cite{briet,universal,chen}.

\begin{lemma}\label{lem:even}
The following facts hold for~\eqref{eq:params}.
\begin{enumerate}
\item $P$ has an independent set of size $a$ and a fitting matrix of rank at most $a$ in characteristic $p$.
\item $H$ has an independent set of size $b$ and a fitting matrix of rank at most $b$ in every characteristic other than $p$, including zero.
\item The real matrix in the second assertion can be the Gram matrix of unit vectors whose rank-one projections have entries in $\frac1b\Z$.
\item $t>ab$.
\end{enumerate}
\end{lemma}

\begin{proof}
Map each subset of size at most $q-1$ to itself if even and to its complement in $[d]$ if odd. The images are even and distinct, since an image obtained by complementation has size at least $d-q+1=3q$. For two sets of the same parity the distance of the images is at most $2q-2$. For opposite parities it is at least $d-(2q-2)=2q+1$. This gives the first independent set.

For the rank bound, write $h=|x\triangle y|$. On the even subsets the condition $q\mid h$ is equivalent to $h=0$ or $h=2q$, since $q$ is odd and $h\le4q-1$. In characteristic $p$,
\begin{equation}\label{eq:coef}
 [z^{q-1}](1+z)^{h-1}=\1_{\{q\mid h\}} .
\end{equation}
Indeed modulo $z^q$, $(1+z)^q=1$ by Frobenius, so the exponent can be replaced by its residue in $\{0,\ldots,q-1\}$. This is valid also at $h=0$ since $1+z$ is a unit. For fixed $x$ the mismatch indicators $\delta_i=\1_{\{x_i\ne y_i\}}$ are affine in the zero-one coordinates of $y$. Using
\[
 (1+z)^{h-1}=(1+z)^{-1}\prod_{i=1}^d(1+z\delta_i)
\]
shows that~\eqref{eq:coef} is represented by a polynomial of degree at most $q-1$ in $y$. The square-free monomials through that degree span all rows of this fitting matrix. Their number is $a$.

Normalize a Hadamard matrix from Lemma~\ref{lem:had} to have first row and first column all ones. After deleting the first column, the minus sets of the rows are even, with mutual distances $2q$. They give a $b$-clique in $P$.

For $x\subseteq[d]$ let $\sigma_x$ be the sign vector with first coordinate one followed by $(-1)^{\1_{\{i\in x\}}}$. Then
\[
 \sigma_x\vt\sigma_y=b-2h.
\]
In characteristic zero or any odd characteristic other than $p$, division by $b$ gives the required fitting matrix for $H$. In the real case put $z_x=\sigma_x/\sqrt b$. The entries of $z_xz_x\vt$ are $\pm 1/b$.

In characteristic two, use the integer $1+h/2$ reduced modulo two. On the diagonal it is one and when $h=2q$ it is zero. In this field its expression is
\[
 1+|x|/2+|y|/2+x\cdot y
\]
with the halves taken over the integers before reduction. The bilinear part has rank at most $d-1$ because the incidence vectors lie in the even subspace. The other terms together have rank at most two as a sum of a row function and a column function. This proves the bound $d+1=b$.

Finally, a random translate of the clique of size $b$ meets the independent set of size $a$ in at most one point. Its expected intersection size is $ab/t$. Equality $ab=t$ is impossible since $p$ divides $b$ but $t$ is a power of two.
\end{proof}

In particular $\alpha(P)=a$ and $\alpha(H)=b$. The price $t/b$ for $P$ from the clique of size $b$ is strictly larger than $a$. The discrepancy will allow continuous variation of prices. The same $b$ and $t$ meet the divisibility requirements of Theorem~\ref{thm:prime}.

\subsection{The odd alphabet}

We give details for an odd-order pair because an even-order construction alone would impose a divisibility condition on the finite code sizes in Theorem~\ref{thm:C}. Let $W$ be the even subspace of $\F_2^7$, and use as vertices its $63$ nonzero vectors. On this set let $P$ join perpendicular distinct vectors and let $H=\overline P$. In the notation for this pair use $p=2$, $a=b=7$, $t=63$.

The alternating form given by dot product on $W$ is nonsingular. Indeed the perpendicular space of $W$ in $\F_2^7$ is spanned by the odd vector $\1$. The automorphism group acts transitively on nonzero vectors. To see this, choose a partner pairing to one with a given vector and continue on their common orthogonal complement, which is again nonsingular and alternating. A linear map between two such symplectic bases preserves the form.

\begin{lemma}\label{lem:odd}
For this pair $P$ has an independent set of size seven and a fitting matrix of rank at most seven in characteristic two. The graph $H$ has an independent set of size seven and a fitting matrix of rank at most seven in every other characteristic.
\end{lemma}

\begin{proof}
The vectors $\1+e_i$ have pairwise dot product one for distinct indices. They are independent as a set of letters in $P$. The binary fitting matrix $1+x\cdot y$ is the Gram matrix of the vectors $\1+x$ in seven coordinates. The seven nonzero vectors in the span of
\[
 e_1+e_2,\quad e_3+e_4,\quad e_5+e_6
\]
are pairwise perpendicular and independent in $H$.

For the other fields use the following realization of the root lines of type $E_7$, as in~\cite[Appendix B]{chen}. Adjoin an eighth zero coordinate to each vector and view it as a subset of $[8]$. Work up to complement. This preserves parity of intersections of even subsets. Each class has a unique representative avoiding coordinate eight. Replace any representative of size six by its complement. We now have two-sets and four-sets, with no two distinct labels representing complementary four-sets.

To a two-set $\{i,j\}$ assign $2(e_i-e_j)$ in a fixed orientation. To a four-set $S$ assign $2\1_S-\1$. All these vectors have coordinate sum zero and squared norm eight. For distinct labels with even intersection the vectors are orthogonal. Indeed two two-sets then have empty intersection. A two-set and a four-set meet in zero or two points. Two different four-sets that are not complementary must intersect in two points if the intersection size is even. The three dot products vanish in the respective cases. Divide the Gram matrix by eight in any characteristic other than two. It fits $H$ and has rank at most seven.
\end{proof}

\subsection{Independent directions for the prices}\label{sec:directions}

Take pairs $(P_j,H_j)$ from distinct primes $p_j$, optionally including the odd alphabet at $p_j=2$. For each index we may replace both graphs by their strong powers with the same exponent $h_j\ge1$. Denote the resulting graphs by $P_j,H_j$ again, and replace $t_j,a_j,b_j$ by their respective powers. After powering, the two graphs need no longer be complements. Their diagonal still gives a code of size $t_j$ because any two unequal tuples differ in some underlying letter. Put
\[
 \Delta_j=\log\left(\frac{t_j}{a_jb_j}\right)>0.
\]
Logarithms are natural throughout. The numbers $\Delta_j$ can be made as large as desired by increasing the powers.

We also reserve distinct \emph{additional} odd primes for relay and end-point graphs $J_\ell,B_\ell$ from Section~\ref{sec:relay}, built from the unpowered even alphabets at those primes. Denote their underlying parameters by $t'_\ell,b'_\ell,p'_\ell$. These primes need never be used for directions of variation. There are infinitely many primes $1\bmod4$. Indeed any odd prime divisor of one plus the square of twice the product of a nonempty finite list of such primes is new and has an element of order four in its multiplicative group.

\begin{proposition}[Simultaneous prices]\label{prop:simplex}
For real parameters $x_j$ in the simplex
\begin{equation}\label{eq:simplex}
 x_j\ge0,\qquad \sum_j x_j/\Delta_j\le1,
\end{equation}
the prices given below are admissible.
\begin{equation}\label{eq:px}
 \price_x(P_j)=(t_j/b_j)e^{-x_j},\qquad
 \price_x(H_j)=b_j e^{x_j}.
\end{equation}
All $J_\ell,B_\ell$ have the constant price $t'_\ell$, and $E_c$ has price $c$. At $x=0$ the prices can be obtained from real unit vectors for the $H$ factors and random cliques for the other factors, expanding each $B_\ell$ into its $H$ and $P$ positions.
\end{proposition}

\begin{proof}
In characteristic zero, use the Gram matrices for the $H$ factors and the cliques of size $b$ for the $P$ factors. For a power, tensor the matrices or use products of independent random cliques. At the vertex $x_j=\Delta_j$ and $x_i=0$ for $i\ne j$, work in characteristic $p_j$. At index $j$ use the fitting matrix of $P_j$ at price $a_j$ and the clique restriction for $H_j$ at price $t_j/a_j$. At every other index the fitting matrix of $H_i$ and the clique in $P_i$ still work. This includes the indices used to build $B_\ell$. Each $J_\ell$ always has the diagonal clique test. For $E_c$ take a random singleton. Lemma~\ref{lem:interp} gives the whole simplex since the logarithms in~\eqref{eq:px} are affine in $x$.
\end{proof}

\section{A bound for a whole code}\label{sec:weighted}

The choices in one position may depend on the message. The estimate we need has a separate term for each word, including its actual choices. The scalar argument is related to the weighted inequalities of~\cite[Sections 8 and 15]{chen} and~\cite[Section 8]{universal}. We give a proof by filling unused positions and then derive a separate equality statement over the reals.

\subsection{Products of complete joins}

Suppose each of $m$ positions offers a finite list of graphs called its parts. A letter chooses a part and then a vertex of that part. The graph of the position is their complete join. Suppose all the labeled parts have admissible prices. For a word $w$ let $F_i(w)$ be its part in position $i$.

\begin{lemma}[Weighted bound]\label{lem:weighted}
Every code $C$ in the product of the joins satisfies
\begin{equation}\label{eq:weighted}
 \sum_{w\in C}\prod_{i=1}^m \frac{1}{\price(F_i(w))}\le1 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose $m>0$ and the code is nonempty. The other cases are immediate. Concatenate $h$ independent copies of the code. Partition the resulting words according to the counts $a_j$ of each labeled part $F_j$ in all $hm$ positions. There are at most $(hm+1)^L$ such classes, where $L$ is the total number of labeled parts. We keep the distinction between part labels even when their underlying graphs coincide.

Fix a nonempty class. Think of an array with a slot for each available part at each position. A word specifies a letter in one slot at each position, leaving the other slots blank. Two distinct words of the class have a distinction in a slot occupied by both, since in a complete join different parts cannot give a distinction. Remove all slots of types with $a_j=0$. For an integer $b\ge2$ sufficiently large, append blank slots of each type so that there are $ba_j$ slots of type $j$. Every word now leaves exactly $(b-1)a_j$ such slots free, though their locations can depend on the word.

Put $U=\prod_j F_j^{a_j}$ and let $M$ be the size of the class. Repeat the class $\ell$ times and fill the remaining slots with an optimal code on $U^{(b-1)\ell}$, using a fixed ordering of the empty slots of each type. Distinct outer words retain a distinction. For identical outer words, the free positions match, so distinct fillings also give a distinction. Hence
\[
 M^\ell\alpha(U^{(b-1)\ell})\le\alpha(U^{b\ell}).
\]
Taking $\ell$th roots and passing to the limit yields
\[
 M\Theta(U)^{b-1}\le\Theta(U)^b,
 \qquad
 M\le\Theta(U)\le\prod_j\price(F_j)^{a_j}.
\]
Thus the total reciprocal price of the class is at most one. The sum of reciprocal prices over the repeated code is the $h$th power of the left side of~\eqref{eq:weighted}. It is at most $(hm+1)^L$. Take $h$th roots and let $h$ grow.
\end{proof}

\subsection{Disjoint unions within a part}

We allow a part $F$ to be a disjoint union of components $F_c$. Here component means a labeled summand, even if its own graph is disconnected. Give each component a positive weight $q_c$ with $\sum_c q_c=1$. If the components have admissible prices, then~\eqref{eq:weighted} remains true with the price for a word using component $c$ of $F$ taken to be
\begin{equation}\label{eq:effective}
 \price(F_c)/q_c .
\end{equation}
Indeed, at each position and for each part independently retain just one component according to the weights. Keep all words surviving this choice. The restricted code lies in a product of joins of the selected components. The distinction of a surviving pair is preserved, since a pair relying solely on different components of the same part cannot survive that selection together. Apply Lemma~\ref{lem:weighted} and take expectations. A given word survives with the product of its component probabilities, giving~\eqref{eq:effective}.

Fix a center $x^*$ in~\eqref{eq:simplex}. Give a component $F_c$ the value $v_c=\price_{x^*}(F_c)$ and take $q_c=v_c/\sum_d v_d$. If $F_c$ is a product of the factors of Proposition~\ref{prop:simplex}, let its vector $z_c$ have coordinates
\begin{equation}\label{eq:vector}
 (z_c)_j=\# P_j-\# H_j .
\end{equation}
We count the powered graphs as single factors. Relay, end-point and isolated-letter factors contribute zero. At $x=x^*+y$ the effective price of a letter from $F_c$ is therefore
\begin{equation}\label{eq:effectivecenter}
 v(F)e^{-z_c\cdot y},\qquad
 v(F)=\sum_d v_d .
\end{equation}

In a schedule, fix a target $T_i$ for each occurrence of channel $i$. Suppose each part $F$ in that channel has $v(F)=T_i f(F)$, where $0<f(F)\le1$. For a word let $z(w)$ be the sum of its vectors and $f(w)$ the product of its factors $f(F)$. The result of the restriction argument is
\begin{equation}\label{eq:word-price}
 \sum_{w\in C}\frac{\exp(z(w)\cdot y)}{f(w)}\le T^n
 \qquad(x^*+y\text{ in the simplex}).
\end{equation}
All vectors in this proof are integral. A word with $z(w)=0$ will be called balanced.

\begin{lemma}[Detection]\label{lem:detect}
Suppose the simplex contains $x^*+[-L,L]^r$, where $r$ is the number of directions, and $0<\eta\le1$ with $\cosh L>1/\eta$. Then every code satisfies
\begin{equation}\label{eq:cosh}
 \sum_{w\in C}\frac{\prod_{j=1}^r\cosh(Lz_j(w))}{f(w)}
       \le T^n.
\end{equation}
In particular $|C|\le T^n$, and equality requires $z(w)=0$, $f(w)=1$ for every word. If all balanced words in a code have $f(w)\le F$ for some $\eta\le F\le1$, then $|C|\le F T^n$.
\end{lemma}

\begin{proof}
Average~\eqref{eq:word-price} over all sign choices $y_j=\pm L$, independently. An unbalanced word contributes at least $\cosh L$ by integrality. A balanced word contributes $1/f(w)$. This proves each assertion.
\end{proof}

The bound holds for all repetitions of a schedule using the same graphs, so the unconditional bound on capacity is also $T^n$. A positive lower bound on the finite observations matters only for the last assertion about $F$.

\subsection{Lists within a Cartesian product}

We will use several choices in parallel in a single channel. Form a product of joins, with letters selecting one option in each join. This graph need not equal the join over tuples of choices. In the product, words using different options in one coordinate can still be distinguished in another. We give the precise version of the weighted argument for this situation.

\begin{lemma}[Partial words]\label{lem:partial}
Suppose there is a finite list of slots labeled by graphs with admissible prices. A partial word occupies some subset of the slots and specifies a vertex in each occupied slot. If any two words in a finite family $C$ have a distinction at a slot occupied by both, then
\[
 \sum_{w\in C}\prod_{j\text{ occupied by }w}\price(F_j)^{-1}\le1.
\]
\end{lemma}

\begin{proof}
Repeat the family $h$ times, treating each concatenation as a partial word. Classify by the number of occupied copies of each original slot. The filling argument in the proof of Lemma~\ref{lem:weighted} applies without change. For the class with no occupied slots there is at most one word. The number of classes is at most $(h+1)^L$ for $L$ slots.
\end{proof}

Thus a choice of a parallel product inside an outer join can be represented by slots for all its constituent parts. A word skips all slots of the alternatives it did not choose. In a disjoint union we first make the independent selections leading to~\eqref{eq:effective}. Products may then be expanded into their slots. In particular~\eqref{eq:word-price} and Lemma~\ref{lem:detect} apply whenever each selected letter has its declared effective value and every surviving distinction is in a shared slot. This formulation will let us combine several tests without assuming that their optimal codes are products.

\section{Using the equality case}\label{sec:slots}

We now pass from the numerical bound to a statement about the letters of a code. In the application requiring this statement all words of a code of size $T^n$ will already be balanced, and none will use components requiring the random selection of~\eqref{eq:effective}. Thus in this section we take a family of partial words as in Lemma~\ref{lem:partial}.

\subsection{Two types of slots}

For real prices at $x=0$ we can use slots of two types.
\begin{enumerate}
\item A clique slot has a random clique meeting each letter with probability $1/c$ and price $c$. A word skipping this slot is always retained. In particular, $E_b$ may be tested by retaining one random letter.
\item A vector slot has price $b$ and real unit vectors in $\R^b$ orthogonal on distinguished pairs. A letter is assigned its rank-one projection $Q_x$, and a blank the identity $I_b$.
\end{enumerate}
Use independent choices in the clique slots, and write $\calD$ for the tensor product of the vector spaces in the second type. Its dimension is $d_0=\prod b$, or one if there are no vector slots. For each surviving word form the tensor product $Q_w$ of its projections, including identity factors in all unused vector slots. Two surviving words cannot be distinguished by a common clique slot. They must therefore have orthogonal projections. It follows that for every outcome,
\begin{equation}\label{eq:packing}
 \sum_{w\text{ surviving}} Q_w\le I_{\calD}.
\end{equation}

\begin{lemma}[Exact coverage]\label{lem:cover}
If the sum of reciprocal prices of the partial words is one for the indicated prices, then~\eqref{eq:packing} is an equality for every supported outcome of the clique choices.
\end{lemma}
\begin{proof}
The normalized trace $\tr Q_w/d_0$ is the reciprocal product of the prices of the occupied vector slots. Survival contributes the reciprocal product for the occupied clique slots. Thus the expected normalized trace of the left side is one. The difference from the identity is positive semidefinite and has expected trace zero. Every supported outcome has trace zero for the difference, hence zero difference.
\end{proof}

We always use finite distributions, so a supported outcome means one of positive probability. In particular an individual word can be kept at every clique slot that it occupies by a suitable supported outcome. This does not assert that all words survive the same outcome.

\subsection{Excluding a relay without its end point}

\begin{theorem}[An unused prime]\label{thm:unused}
Suppose the reciprocal prices sum to one and a clique slot offers the graph $J$ of Theorem~\ref{thm:prime}, with the uniform choice of its automorphism cliques $K_\pi$. If every letter projection of every occupied vector slot has entries in $\Z_{(p)}$, no word can use that $J$ slot.
\end{theorem}

\begin{proof}
Remove vector slots that are never occupied. Fix a supported outcome at all clique slots except the specified one. For surviving words leaving that slot blank, sum their projections to get $Q_0$. For the surviving words using letter $(u,v)$ there, let $S_{uv}$ be the sum of their projections. Within one such class the specified position cannot give a distinction, so the terms are pairwise orthogonal projections. Their sum is a projection. Its entries lie in $\Z_{(p)}$ by closure of the ring under addition and multiplication.

Two classes whose labels are adjacent in $J$ are also orthogonal to each other, for again no distinction can occur there. Words leaving the slot blank must be distinguished elsewhere from every word. Thus $Q_0$ is a projection orthogonal to all $S_{uv}$. By Lemma~\ref{lem:cover}, for every automorphism $\pi$,
\[
 Q_0+\sum_u S_{u,\pi u}=I_{\calD}.
\]
Apply Theorem~\ref{thm:prime} with $D=I_{\calD}-Q_0$. Every $S_{uv}$ is zero. Since the summands are positive semidefinite with positive trace, there were no surviving words using the slot. If any original word had used it, some outcome of the other clique tests would have kept that word.
\end{proof}

\begin{corollary}[Distinct relays]\label{cor:distinct}
Use the graph families of Proposition~\ref{prop:simplex}, with each $B_\ell$ expanded into its two positions. Suppose a family of partial words has sum of reciprocal prices one at $x=0$. If no word uses any $B_\ell$ for a particular index $\ell$, then no word uses any $J_\ell$.
\end{corollary}

\begin{proof}
Use the real representations of Lemmas~\ref{lem:even} and~\ref{lem:odd}, with clique restrictions on $P$ factors and random singletons on copy labels. For the odd-order pair one may use the ambient eight-dimensional space restricted to the sum-zero hyperplane, of dimension seven. To keep track of denominators in this case it is convenient to view its projections as eight-by-eight matrices, with the identity on the hyperplane represented by $I_8-\1\1\vt/8$. The entries of this identity and of the letter projections lie in $\frac18\Z$. Tensor products and sums may be taken in these ambient coordinates, using the projection onto the whole tensor subspace as its identity. The partial-trace and rank argument uses the actual dimension of the subspace.

All other vector slots come from even-order pairs at primes $p_j$ or $p'_k$ with $k\ne\ell$. Their projections have denominators dividing products of numbers $4p_j^2$ and $4(p'_k)^2$, which are prime to $p'_\ell$. The absent $B_\ell$ slots can be dropped entirely. Theorem~\ref{thm:unused} excludes each $J_\ell$ slot.
\end{proof}

\begin{remark}\label{rem:quantifier}
The hypothesis in Corollary~\ref{cor:distinct} concerns absence from the \emph{entire code}. It would be stronger to infer from a relay in a particular word that its end point occurs in that very word. We will use only the stated implication. The form of~\eqref{eq:criterion} makes this distinction essential.
\end{remark}

\section{Encoding an integer schedule}\label{sec:packets}

We next specify which choices occur in a channel. We use the word \emph{list} for a finite nonempty sequence of channel indices, with distinct names for its occurrences. The count vector $g$ of the list has $g_i$ occurrences of index $i$. The ordering of the physical uses of a channel will not be constrained. Names allow several different lists to have the same count vector.

\subsection{A balance equation for a list}

For a list of length $h$ introduce $h-1$ new directions used only for that list. In this space give the occurrences the vectors
\begin{equation}\label{eq:lists}
 e_1,e_2,\ldots,e_{h-1},\qquad
 -\sum_{k=1}^{h-1}e_k .
\end{equation}
Use the zero vector at $h=1$. Each occurrence is an option of its indicated channel, and a word selects one option at each position. For any particular list, if the occurrence counts are $u_1,\ldots,u_h$, then the vector sum on its directions has entries $u_j-u_h$. Thus balance is equivalent to using every occurrence equally often. In that case the selected positions can be partitioned into complete copies of the lists by pairing the first use of each occurrence with the first uses of the others, and so on. Conversely a sum of count vectors specifies a balanced selection at exactly that schedule, since the physical positions of each index may be permuted arbitrarily.

For example, a list with channel indices $1,1,2$ has two directions. Each use of its first option in channel $1$ contributes $(1,0)$, the second $(0,1)$, and a use in channel $2$ contributes $(-1,-1)$. Balance without other lists forces the schedule to be a multiple of $(2,1)$. Keeping the two options for channel $1$ distinct is essential here.

We may use separate copies of this procedure in parallel. A position participating in two parallel tests makes a choice in each. The directions of the two tests are disjoint, so each balanced test gives a decomposition of the same schedule, potentially into different lists.

\subsection{Turning the vectors into graphs}

Use one direction of Proposition~\ref{prop:simplex} for each coordinate. For a vector $v\in\Z^r$, put
\[
 L(v)=\prod_{j=1}^r P_j^{v_j^+}H_j^{v_j^-},\qquad
 v_j^+=\max\{v_j,0\},\quad v_j^-=\max\{-v_j,0\}.
\]
At a center $x^*$ where all prices are rational its value is a positive rational number
\[
 c(v)=\prod_j\price_{x^*}(P_j)^{v_j^+}
                 \price_{x^*}(H_j)^{v_j^-}.
\]
With each list we may associate one of the factors $J_\ell,B_\ell$, or no such factor. Place it at just one specified occurrence, say the first. This has no effect on the vector and multiplies the value by $t'_\ell$ when present.

The following elementary choice of center will suffice until Section~\ref{sec:arithmetic}. For $L$ chosen as in Lemma~\ref{lem:detect}, take an integer $K>e^L$ and set $x_j^*=\log K$ in all $r$ directions. Choose the powers so large that
\[
 \sum_{j=1}^r\frac{\log K+L}{\Delta_j}<1 .
\]
By~\eqref{eq:px} the center prices are rational. With no directions the balancing requirement is vacuous. All subsequent statements then use a single numerical bound.

It is useful to distinguish the graph of a \emph{physical option} from that of an occurrence in a test. At a position making several simultaneous choices we take their product, with vector the sum on the distinct direction spaces. Write $W$ for the resulting graph, containing the $L(v)$ factors and any $J_\ell,B_\ell$ factors, and $c(W)$ for its value. If the desired value is $T_i f$ at a position of channel $i$, take the physical option
\begin{equation}\label{eq:copies}
 E_{T_i f/c(W)}\, W .
\end{equation}
For a finite set of options and rational factors $0<f\le1$, the number of copies is a positive integer whenever $T_i$ is a sufficiently large multiple of a fixed integer. For example, use the least common multiple of the denominators of all $f/c(W)$ in lowest terms and then double it. All options of a channel are placed in complete join. We can replace the product of parallel joins by this join over tuples of options because we need only the lower codes associated with a \emph{fixed} tuple pattern and the upper bound for a complete join. We do not claim equality of the two graphs.

With these multiplicities every option has the required effective value and uses $O(T_i)$ vertices. In detail, its order divided by $T_i$ is $f|V(W)|/c(W)$, a constant for a fixed option. The total number of options is fixed before choosing the capacities. The assertion persists for independently chosen $T_i$.

\begin{lemma}[Balanced selections]\label{lem:balanced}
Fix a complete pattern of options in a schedule and suppose their vector sum is zero. For each $\ell$ let $m_\ell,k_\ell$ count the $J_\ell,B_\ell$ factors. If $m_\ell=0$ or $k_\ell\ge1$ for every $\ell$, then this pattern admits a code of size
\[
 T^n\prod_{\text{positions}} f .
\]
If there are indices with $m_\ell>0$ and $k_\ell=0$, the pattern still admits this number multiplied by
\[
 \prod_{\ell:\,m_\ell>0,\ k_\ell=0}
       \frac{\alpha(P'_\ell)\omega(P'_\ell)}{t'_\ell},
\]
where $P'_\ell$ is the graph used to construct $J_\ell$.
\end{lemma}

\begin{proof}
Regroup the factors of the prescribed product. Balance permits matching every $P_j$ with an $H_j$. Each pair contributes the full product of its two prices by the diagonal code. All copy labels contribute their full value. Proposition~\ref{prop:relay} gives the stated code size for each group of $J_\ell,B_\ell$ factors. These codes can be used independently, so their sizes multiply. Since the product of the values was $T^n\prod f$, the result follows.
\end{proof}

For any full code, Lemma~\ref{lem:detect} forces all vectors to sum to zero word by word and all factors $f$ to be one. In that case each word has price $T^n$ also at $x=0$, since its total vector vanishes. No interpolation loss is then possible. This is the link between the balancing test and the projections of Section~\ref{sec:slots}.

\subsection{A list for a single ideal}

Fix one of the sets in~\eqref{eq:criterion}, denoted by $S_0$. Choose finite generating lists of nonzero elements of $U$ and $M$. For a trivial monoid the corresponding generating list is empty. We take $0\notin A$. If $0\in A$, then $S_0=M$ and we replace $U$ by $M$ and $A$ by the empty set. We can discard the entire ideal part when $A$ is empty.

Use a separate relay pair $J_\ell,B_\ell$ for this test. The available lists in the test are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Count vector & Extra factor & Where placed\\
\midrule
Generator of $U$ & none & \\
Member of $A$ & $B_\ell$ & first occurrence\\
Generator of $M$ & $J_\ell$ & first occurrence\\
\bottomrule
\end{tabular}
\end{center}
When $A$ is empty, use just the first row and take the list $G_M$ below to be empty. Give all these options factor $f=1$. Different rows with the same count vector are kept as different lists.

A balanced pattern in this test gives a decomposition
\begin{equation}\label{eq:decomp}
 n=u+\sum_{a\in A} c_a a+\sum_{g\in G_M}d_g g ,
\end{equation}
where $u\in U$, $G_M$ is the chosen generating list of $M$, and $c_a,d_g$ are nonnegative integers. If some $c_a>0$, the other terms lie in $M$, so $n\in A+M$. If all $c_a$ and all $d_g$ are zero, then $n\in U$. Conversely $n\in U$ can be sent using only the first row, and $n\in A+M$ can be sent using one list of the second row and lists of the third. Lemma~\ref{lem:balanced} provides the full count in either case.

For $n\notin S_0$ the two conclusions hold separately across all patterns.
\begin{equation}\label{eq:bad}
 \begin{gathered}
 \text{No balanced pattern has a }B_\ell\text{ factor.}\\
 \text{Every balanced pattern has a }J_\ell\text{ factor.}
 \end{gathered}
\end{equation}
If no decomposition exists at all, there is no balanced word. Otherwise the assertions follow respectively by the ideal property and $n\notin U$. They hold before any words are combined into a code.

\section{All schedules at once}\label{sec:realization}

\subsection{A supply of capacity at every channel}

A schedule may fail to lie in the cone of the available lists, in which case no positive multiple of it can balance. To arrange~\eqref{eq:mult}, we need additional options without creating any new exact schedules.

Choose one new prime and its relay $J_*$, with no corresponding end point in any option. Fix an integer $K_*\ge1$. In each channel $i$ introduce a list of $K_*$ occurrences of that channel, with private directions as in~\eqref{eq:lists}. It uses one $J_*$ at the first occurrence, has factor one throughout, and is offered as a separate alternative to the ordinary options. The occurrences are tagged by channel. Thus a choice of one of these options makes no other choices at that position. Use the same prime for all these supplementary lists.

For each $i$ and each $q\ge1$, one can use $q$ complete copies of the supplementary list in the schedule $qK_* e_i$. Formula~\eqref{eq:path} and the diagonal matching on the other factors give
\begin{equation}\label{eq:supply}
 \alpha(X_i^{qK_*})\ \ge\
 \frac{\alpha(P'_*)\omega(P'_*)}{t'_*}\, T_i^{qK_*}.
\end{equation}
This constant is independent of $q$. Hence $\Theta(X_i)\ge T_i$. The upper bound from~\eqref{eq:word-price} and~\eqref{eq:supercap} now give~\eqref{eq:mult} on every schedule.

Suppose a code of size $T^n$ exists. All its words balance, and the numerical inequality at $x=0$ holds with equality, as noted after Lemma~\ref{lem:balanced}. By Corollary~\ref{cor:distinct}, no word uses $J_*$. Since the supplementary list must be used in complete copies, no word uses even one of its occurrences. This proof allows mixing with all the ordinary choices in other words.

\subsection{Combining the tests}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix a presentation
\[
 S=\bigcap_{\ell=1}^h \big(U_\ell\cup(A_\ell+M_\ell)\big).
\]
We may assume $h\ge1$ by including the trivial test $\N^s$. In each channel, form the ordinary options by taking one occurrence of that channel in every test and forming the tuple of these occurrences. Use the graph product in~\eqref{eq:copies}, with the indicated $J_\ell,B_\ell$ for each test. If a channel has no available occurrence in one test, it has no ordinary option. In every channel also offer the supplementary choices of the preceding subsection, with $K_*=1$. All options are placed in complete join and have factor one. Use mutually distinct primes for all the directions and the $h+1$ relay pairs. The argument above ensures multiplicativity.

If $n\in S$, in each test choose a decomposition using just $U_\ell$ or using an anchor from $A_\ell$ and generators of $M_\ell$. Align the choices at the physical positions of each channel in any order. Such alignment is possible because each test uses exactly $n_i$ positions of channel $i$. The resulting pattern has zero total vector. Every relay used in it has an end point, so Lemma~\ref{lem:balanced} gives the ideal code size $T^n$.

Conversely, suppose a code has size $T^n$. We have proved that every word balances and all supplementary choices are absent. Thus every word decomposes the schedule in every test. If some test rejects $n$,~\eqref{eq:bad} shows that the corresponding end point is absent from the entire code. Corollary~\ref{cor:distinct} then excludes its relay throughout the code as well. This contradicts the second assertion of~\eqref{eq:bad} for any word. The code is nonempty since $T^n\ge1$. Thus $n\in S$.

Take all $T_i=R$ with a common multiple of the finitely many prescribed divisors. The order bound follows from~\eqref{eq:copies}. We can ensure at least two distinguishable letters by doubling this common multiple. Lemma~\ref{lem:padding} makes every graph connected of diameter two and permits padding to a common order.
\end{proof}

\begin{corollary}\label{cor:indscales}
For $S\in\calI_s$ there are integers $D,C>0$ such that every choice of positive multiples $T_i$ of $D$ admits the same conclusion with capacities $T_i$ and respective orders at most $CT_i$, omitting the common-order requirement.
\end{corollary}

\begin{proof}
No alignment of the copy labels was required. At a channel $i$ only the integrality of its own counts in~\eqref{eq:copies} was used.
\end{proof}

\subsection{Examples of the tests}

\begin{example}[A prescribed ray]
Take $U$ generated by $(2,3)$ and $A=\varnothing$. The only ordinary list has five occurrences. At the schedule $(2t,3t)$ every position can use the ordinary list and the resulting product has the full code. In any attaining code the supplementary choices are absent. Thus every word has counts $(2t,3t)$ for some $t$. In particular neither graph ever attains at a positive length in isolation.
\end{example}

\begin{example}[A strict inequality]\label{ex:strict}
Let $M$ be generated by $(1,0)$ and $(1,1)$, let $U=\{0\}$ and let $A=\{(1,0)\}$. Then $A+M$ is exactly the set of pairs with $m>n$. A pair $(k,k)$ with $k>0$ can use $k$ lists of type $(1,1)$ but cannot use the anchor. At such schedules vector balance alone would allow equality. The prime obstruction rules it out even for codes using different orders of the two occurrences in different words.
\end{example}

\begin{example}[A finite exception on one line]
For $S=\{0,(1,1)\}\cup\{(m,n):m\ge2\}$ take $U$ generated by $(1,1)$, $A=\{(2,0)\}$ and $M=\N^2$. In particular an ordinary unmarked copy of $(1,1)$ cannot enable an extra use of $(0,1)$ at full rate. The latter is a marked generator of $M$.
\end{example}

These examples illustrate why it is useful to separate ordinary affine generators from the generators of the ideal. A graph with a positive ordinary code can still lack the end point needed by a relay.

\section{The geometry in rank two}\label{sec:algebra}

We give the additive facts needed for Theorem~\ref{thm:A}. There are two separate issues. First, an affine monoid need not contain all lattice points of its cone, but the interior beyond a fixed translate is filled. Second, a semilinear monoid may have infinitely many generators approaching either boundary ray. The tests in~\eqref{eq:criterion} will treat the two boundaries separately.

\subsection{Finite and semilinear operations}

We use the componentwise order on $\N^d$. Every subset has finitely many minimal elements. Indeed any infinite sequence has an infinite subsequence nondecreasing in its first coordinate, by taking either infinitely many repeats of a value or an increasing subsequence. Repeat for the remaining coordinates. An infinite sequence of distinct minimal elements would contradict the resulting comparability. Every point of a subset dominates a minimal point of it, by minimizing the sum of the coordinates below that point.

It follows that the nonnegative integral solutions of $Ax=0$ for an integer matrix $A$ form an affine monoid. The finitely many minimal nonzero solutions generate it by subtraction and induction on the coordinate sum. Likewise the solutions of $Ax=b$ are a finite union of translates of the homogeneous solution monoid. Take the minimal solutions as translates and subtract one from any solution dominating it. This also allows an empty solution set.

\begin{lemma}\label{lem:semiops}
Finite intersections of linear sets are semilinear. A monoid obtained by intersecting finitely many affine monoids is affine.
\end{lemma}

\begin{proof}
To intersect $a+P\N^d$ and $b+Q\N^e$, solve
\[
 Px-Qy=b-a,\qquad (x,y)\in\N^{d+e}.
\]
Map the solutions by $(x,y)\mapsto a+Px$. The preceding argument gives a finite union of linear sets. In the homogeneous case the solutions and their linear images are affine monoids. Distribute finite intersections over unions to iterate.
\end{proof}

In particular every member of $\calI_s$ is semilinear. If
\[
 S=\bigcup_{j=1}^r(a_j+M_j)
\]
is an additive submonoid with each $M_j$ affine, let $L=\Z S$ be the subgroup generated by $S$. Each period $v\in M_j$ belongs to $L$, since $a_j+v$ and $a_j$ are both in $S$. Moreover $v$ lies in the closure of the nonnegative real cone generated by $S$, because
\[
 v=\lim_{k\to\infty}k^{-1}(a_j+kv).
\]
It follows that the closed cone $C$ of $S$ is the polyhedral cone generated by the finite list of all $a_j$ and all chosen generators of the $M_j$. To see closedness directly, discard zero vectors and intersect the cone with the hyperplane $\sum_i x_i=1$. The section is the convex hull of the finitely many rescaled vectors. It is compact, and the sum of the coordinates controls the rescaling factor. In particular $C$ is pointed and contained in the nonnegative orthant.

\subsection{The affine case and its conductor}

The rank-zero case is trivial. If the rank is one, all nonzero points of $S$ are nonnegative integer multiples of one primitive integral vector on the ray. Any additive submonoid of $\N$ with least positive element $d$ is generated by $d$ and the least members of the residue classes modulo $d$ that occur. Each larger member of the same class differs by a nonnegative multiple of $d$. Thus every rank-one case is already affine, without any semilinearity assumption.

For rank two let $r_1,r_2$ be the primitive generators in $L$ of the two boundary rays of $C$. These exist because the rays contain nonzero members of the finite integral generating list of $C$ just described. Primitivity here refers to the lattice $L$ in its own real span. A subgroup of $\Z^s$ on a rational line is a group of integer multiples of a single vector, as one sees by taking the least positive nonzero coordinate on that line.

Write $\lambda_1,\lambda_2$ for the coordinate functions in the basis $r_1,r_2$. There exists $d\ge1$ with $d\lambda_i(L)\subseteq\Z$ for $i=1,2$. For instance choose a nonsingular two-by-two coordinate minor of the matrix with columns $r_1,r_2$ and take the absolute determinant. Put
\[
 h_i=d\lambda_i,\qquad \Lambda=C\cap L.
\]
The heights $h_i$ are nonnegative integral on $\Lambda$. To prove $\Lambda$ affine, subtract the integer parts of the two coordinates times $r_i$ to reduce to the bounded half-open parallelogram
\[
 \{x:0\le\lambda_1(x)<1,\ 0\le\lambda_2(x)<1\}.
\]
Its intersection with the lattice is finite. That intersection together with the ray vectors generates $\Lambda$.

\begin{lemma}[Interior translate]\label{lem:conductor}
There is $c\in S$ with $c+\Lambda\subseteq S$.
\end{lemma}

\begin{proof}
Let $V$ be a finite list generating $C$ made of the bases $a_j$ and the nonzero chosen period vectors above. Let $M$ be the affine monoid generated by $V$. The vector $c_0=\sum_j a_j$ has
\[
 c_0+M\subseteq S.
\]
Indeed any combination of the period generators of the $j$th component can be added to $a_j$, and any further bases can be added using closure of $S$ under sums. This argument accounts for periods which individually need not lie in $S$.

The group generated by $M$ is $L$. One inclusion follows since $V\subset L$, the other since $S\subset M$. For $x\in\Lambda$ write $x=\sum_{v\in V}\beta_v v$ with $\beta_v\ge0$. Subtract $\sum_v\lfloor\beta_v\rfloor v$ to get a point $e$ of the finite set
\[
 E=L\cap\left\{\sum_{v\in V} u_v v:0\le u_v\le1\right\}.
\]
For each $e\in E$ choose $y_e,z_e\in M$ with $e=y_e-z_e$. Then $z=\sum_{e\in E}z_e$ belongs to $M$ and $z+e\in M$ for every $e\in E$. We obtain $z+\Lambda\subseteq M$. Taking $c=c_0+z$ proves the assertion.
\end{proof}

In particular, for points of $\Lambda$ the only possible exceptions to membership in $S$ have either $h_1(x)<h_1(c)$ or $h_2(x)<h_2(c)$. A strip with threshold zero is empty and can be omitted.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.64]
\fill[ink!5] (0,0) rectangle(13,9);
\fill[sea!17] (4,3) rectangle(13,9);
\fill[rust!16] (0,0) rectangle(4,9);
\fill[rust!16] (4,0) rectangle(13,3);
\foreach \x in {0,...,12}{\foreach \y in {0,...,8}{
 \fill[ink!35] (\x,\y) circle(1.15pt);}}
\draw[ink,->] (-.35,0)--(13.6,0)node[right]{$h_1$};
\draw[ink,->] (0,-.35)--(0,9.6)node[above]{$h_2$};
\draw[sea,thick] (4,9)--(4,3)--(13,3);
\fill[sea](4,3)circle(3pt)node[above right]{$c$};
\node[fill=white,rounded corners=2pt] at (8.5,6.5) {$c+\Lambda$};
\node[rotate=90,fill=white,rounded corners=2pt] at (1.55,5.7) {$h_1<h_1(c)$};
\node[fill=white,rounded corners=2pt] at (8.7,1.4) {$h_2<h_2(c)$};
\end{tikzpicture}
\caption{The two boundary tests in lattice coordinates. The grid is schematic. The actual height pairs can form a proper sublattice.}
\end{figure}

\subsection{A test for one boundary}

Fix one height $h=h_i$ with threshold $K=h(c)\ge1$. The zero ray of $h$ is generated by the other primitive vector, denoted $r$. Write $r'$ for the ray vector of positive height. Inside $\Lambda$ let
\[
 D=\{x:h(x)<K\},\qquad D^+=\{x:h(x)\ge K\}.
\]

\begin{lemma}[Tails in a strip]\label{lem:strip}
For some integer $q\ge1$ and finite sets $F,A\subseteq S\cap D$,
\[
 S\cap D=F\ \cup\ \bigcup_{a\in A}(a+\N q r).
\]
\end{lemma}

\begin{proof}
Intersect each component $a_j+M_j$ with $D$. There are only finitely many choices of multiplicities for period generators of positive height, since their heights are positive integers and all heights add. Each remaining period has height zero and belongs to $\N r$. Thus the intersection is a finite union of translates of submonoids of $\N r$, with each translate lying entirely in the strip. A trivial monoid contributes a singleton. For a nontrivial one, the residue argument from the rank-one case writes it as a finite union of progressions of step its least positive multiple of $r$. Replace the finitely many steps by a common multiple by splitting progressions into residue classes. If no progression occurs, take $q=1$.
\end{proof}

We seek a single test which is exact inside $D$ and accepts every point of $D^+$. A first idea would be to try to generate all of $D^+$ by the ordinary lists. One cannot just add the full rays as ordinary generators, since $r$ has height zero and can extend an isolated point of $F$ along an entire ray. The next device puts the high points into the ideal instead.

\begin{proposition}[Strip test]\label{prop:strip}
There are affine monoids $U\subseteq M\subseteq\Lambda$ and a finite subset $A'\subseteq M$ with
\[
 U\cup(A'+M)=(S\cap D)\cup D^+ .
\]
\end{proposition}

\begin{proof}
Choose $q,F,A$ as in Lemma~\ref{lem:strip}. Choose an integer $b\ge1$ so that $h(br')\ge K$. The set $D^+$ is a finite union of translates of
\[
 M_0=\N q r+\N b r'.
\]
Indeed, from a high point subtract as many $qr$ as possible while staying in $\Lambda$, then as many $br'$ as possible while staying in $D^+$. The final points have bounded coordinates in the basis $r,r'$ and belong to $L$. There are only finitely many, forming a set $B\subseteq D^+$ with $D^+=B+M_0$.

Let $U$ be generated by $F$. Let $M$ be generated by
\[
 F\cup A\cup B\cup\{qr,br'\},
 \qquad A'=A\cup B .
\]
These choices give the inclusion of the right side in the left side of the desired identity. For the other inclusion consider a point of the left side whose height is below $K$. If it belongs to $U$, it belongs to $S$ by closure under addition. Otherwise it has an expression in $A'+M$. No element of $B$ or $br'$ can occur, by the height constraint. Hence the initial term is an $a\in A$. All terms $qr$ can be absorbed into the progression beginning at $a$. All remaining terms belong to $F\cup A\subseteq S$. Therefore the point belongs to $S$ as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The cases of rank at most one were treated above. In rank two intersect the affine test $\Lambda$ with the strip tests for the two heights, omitting any empty strips. Each test contains $S$. A point passing them all is in $\Lambda$ and belongs to $S$ if in either strip. Otherwise its difference from $c$ has nonnegative coordinates in the ray basis and belongs to $L$, so Lemma~\ref{lem:conductor} puts it in $S$. We have shown $S\in\calI_s$. Apply Theorem~\ref{thm:B}.
\end{proof}

\subsection{A limitation of the description}

The following example separates our sufficient class from all semilinear monoids. It is a limitation of the decomposition by ideals, independent of the graph question.

\begin{proposition}\label{prop:outside}
The semilinear submonoid
\[
 \begin{split}
 S={}&\{(0,0,0)\}\\
 &{}\cup\{(x,0,1):x\in\N\}
       \cup\{(0,y,1):y\in\N\}\\
 &{}\cup\{(x,y,z):x,y\in\N,\ z\ge2\}
 \end{split}
\]
does not belong to $\calI_3$.
\end{proposition}

\begin{proof}
Adding two nonzero members gives last coordinate at least two, and the displayed sets are linear or singletons. Consider one test $U\cup(A+M)$ containing $S$. Its affine monoid $M$ contains a positive multiple of each of $e_1,e_2$. For instance to express all $(x,0,1)$ by finitely many generators, at most one generator of positive third coordinate can enter, while all used generators have second coordinate zero. Unbounded $x$ then requires a positive multiple of $e_1$. The other case is symmetric.

If $(0,0,1)$ lies in $A+M$, every $(k,k,1)$ with $k$ a common multiple of the two ray steps lies in that ideal. Otherwise $(0,0,1)\in U$. If $U$ contains a positive multiple of each ray we again have the assertion for multiples of two fixed steps. In the remaining case suppose, after interchanging the coordinates if necessary, that $U$ contains no positive multiple of $e_1$. Then it contains only finitely many $(x,0,1)$, by the same finite generation argument. For every sufficiently large $k$ we have $(k,0,1)\in A+M$, hence $(k,k,1)\in A+M$ if $k e_2\in M$.

Thus each test contains all $(k,k,1)$ for sufficiently large multiples of some fixed positive integer. Any finite intersection containing $S$ contains such a point for $k>0$, and this point lies outside $S$.
\end{proof}

\section{Prescribing a finite table of fractions}\label{sec:rational}

We first treat the case of fixed rational fractions. A table $f_n$ on $\calE$ will be called compatible with $S$ if
\begin{equation}\label{eq:compatible}
 \begin{gathered}
 0<f_n\le1,\qquad f_n=1\ \Longleftrightarrow\ n\in S,\\
 f_u f_v\le f_{u+v}\quad (u+v\in\calE).
 \end{gathered}
\end{equation}
The constraints imply $f_0=1$ since $0\in S$. For any decomposition of a member $n\in\calE$ into a finite sum of schedules, all the summands and all partial sums lie in $\calE$. Thus the product of their fractions is at most $f_n$.

\begin{theorem}[Rational tables]\label{thm:rational}
Let $S\in\calI_s$ and let $\calE$ be a finite down-set containing zero. For every compatible rational table $f$ there are positive integers $D,C$ such that for all positive multiples $T_i$ of $D$ there are graphs satisfying~\eqref{eq:mult}, with attaining schedules $S$, and
\[
 \alpha(X(n))=f_n T^n\qquad(n\in\calE).
\]
Each graph may be taken connected of diameter two on at most $CT_i$ vertices.
\end{theorem}

\subsection{Making short balanced patterns exact}

Fix $N=\max_{n\in\calE}|n|$. At schedules of length at most $N$ we would like every balanced pattern in the ordinary part of the construction to be a legal attaining pattern. In Section~\ref{sec:realization} there could be balanced patterns containing a relay without an end point. Although they could never give equality, the resulting strict inequality alone does not give a quantitative upper bound. We remove them for these short schedules.

\begin{lemma}[Long periods]\label{lem:long}
For a test $U\cup(A+M)$ with $A\ne\varnothing$ and $0\notin A$, we can keep the generating lists of $U$ and replace the remaining lists by finitely many new ones so that
\begin{enumerate}
\item the attainable decompositions with an end point are precisely the members of $A+M$,
\item every relay list has length greater than $N$,
\item the rejection implication~\eqref{eq:bad} is unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $v_1,\ldots,v_r$ be the chosen nonzero generators of $M$ and put $K=N+1$. Use relay lists $K v_j$ and end-point lists indexed by all vectors
\[
 a+\sum_{j=1}^r c_j v_j,\qquad a\in A,\quad 0\le c_j<K.
\]
Here the notation for a list gives its count vector. Division with remainder on each multiplicity proves the first assertion in the direction of realization. Conversely any end-point list is in $A+M$, and any addition of ordinary, relay or other end-point lists preserves membership in that ideal. The second assertion follows from $|v_j|\ge1$. For the third, the end point still implies membership, and a pattern using neither relay nor end point still lies in $U$.
\end{proof}

Apply this change simultaneously to all tests and take supplementary lists of length $K_*=N+1$. We refer to the ordinary and supplementary choices now obtained as the \emph{unit options}, since they have factor one. Their directions and multiplicities can be chosen after all further options have been specified. A balanced choice of unit options in at most $N$ positions contains no relay list and no supplementary list. It follows that its schedule belongs to $S$.

\subsection{The remaining options}

For each $g\in\calE\setminus S$ introduce a list of count vector $g$ in its own directions. Give its first occurrence the factor $f_g$ and every other occurrence factor one. These options are alternatives to the unit options. In particular a position used by such a list does not participate in any of the ordinary tests. Use~\eqref{eq:copies} with a common multiple large enough for all factors, and put
\[
 \eta=\min_{n\in\calE} f_n.
\]
Fix the center before taking the common multiple, with $\cosh L>1/\eta$ and a cube of half-width $L$ about the center as in Lemma~\ref{lem:detect}.

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
For a schedule $n\in\calE$ consider any balanced word. Its unit choices have schedule $u\in S$. The other positions are partitioned by balance into complete lists from $\calE\setminus S$, of count vectors $g_1,\ldots,g_k$, say. Then
\[
 n=u+g_1+\cdots+g_k,\qquad
 f(w)=\prod_{j=1}^k f_{g_j}\le f_n ,
\]
since $f_u=1$ and~\eqref{eq:compatible} applies. Lemma~\ref{lem:detect} bounds the code size by $T^n f_n$. If $n\notin S$, use the single list for $n$ and apply Lemma~\ref{lem:balanced} to attain this size. If $n\in S$, the ordinary choices already attain it.

At any schedule, Lemma~\ref{lem:detect} requires a code of size $T^n$ to use only balanced words with factor one. None of the added lists can occur because it would have to occur in full, including its first position of factor less than one. The proof of Theorem~\ref{thm:B} now applies unchanged to the unit choices. The supplementary lists give the lower bound on capacity and cannot lie in a full code. Finally~\eqref{eq:copies} and Lemma~\ref{lem:padding} give the size and diameter assertions.
\end{proof}

\begin{example}[Indistinguishable observations]\label{ex:prefix}
Fix $N\ge1$ and let $\calE=\{n:|n|\le N\}$ in two dimensions. For any finite selection of different rational rays in the nonnegative quadrant choose a nonzero integral vector $v$ of length greater than $N$ on each ray. Take the monoids $\N v$ and also the zero monoid. For each of them the same table
\[
 f_0=1,\qquad f_n=\frac12\quad(1\le|n|\le N)
\]
is compatible. We can take a common $T$ by taking a multiple of all the divisors and then pad all graphs to the same order. Each pair has the same capacity at every schedule and exactly the same initial table, even though their nonzero attaining schedules are disjoint. One can also include, for example, the ideal consisting of all lengths greater than $N$ together with zero. Indeed the positive part is generated as an ideal of $\N^2$ by the schedules of length $N+1$.
\end{example}

\subsection{Extension past the finite table}

An exact formula is possible on the whole orthant for an important class of tables. Suppose now that $f:\N^s\to(0,1]$ is supermultiplicative, $f_0=1$, and its range is finite. Suppose also that on each coordinate ray at least one positive multiple $d_i e_i$ has value one. We shall use the partial order from Section~\ref{sec:algebra} to select finitely many schedules witnessing all the values.

\begin{lemma}\label{lem:finitevalues}
Under these hypotheses there is a finite set $E\subset\N^s\setminus\{0\}$ such that every $n$ is a sum of members of $E$ with product of their $f$ values exactly $f_n$. In particular the schedules of value one form an affine monoid.
\end{lemma}
\begin{proof}
Include all $d_i e_i$. Within each residue class modulo the $d_i$ coordinatewise and each value of $f$, include every nonzero minimal schedule of that value in that class, using the componentwise order. There are only finitely many by the minimal-elements argument. Every schedule dominates such a minimal schedule or the zero schedule of the same residue and value. Its difference from that schedule is a sum of $d_i e_i$. This yields the required product. If the resulting value is one, every summand has value one. Conversely any sum of such elements has value one.
\end{proof}

\begin{theorem}[Entire rational profiles]\label{thm:entire}
Every $f$ as in Lemma~\ref{lem:finitevalues} with rational range admits a list with~\eqref{eq:mult} and
\[
 \frac{\alpha(X(n))}{T^n}=f_n\qquad\text{for every }n\in\N^s.
\]
The $T_i$ can be independently chosen sufficiently divisible integers. Each graph can be connected of diameter two with order $O_f(T_i)$.
\end{theorem}
\begin{proof}
For each member $g$ of the finite set in Lemma~\ref{lem:finitevalues}, use one list of count vector $g$. Its initial occurrence has factor $f_g$ and the others have factor one. There are no relays. Take $\eta$ to be the minimum of the finite range of $f$. Use~\eqref{eq:copies} and Lemma~\ref{lem:detect} at this floor. For a balanced word the product of the factors is at most $f_n$ by supermultiplicativity. The decomposition from Lemma~\ref{lem:finitevalues} attains $f_n T^n$ by Lemma~\ref{lem:balanced}. Each $d_i e_i$ has value one, so the capacities have the required lower bound, and the upper bound holds at every schedule. Padding gives the remaining assertions.
\end{proof}

In one dimension the finite-range question with a positive equality length is treated with sharper scale control in~\cite[Theorem 14.4]{chen}. In several dimensions the hypothesis on every ray supplies the finite witnesses used above. A finite range alone need not do so, as the relay identity~\eqref{eq:path} illustrates.

\section{An arithmetic expansion at different scales}\label{sec:arithmetic}

The number of copies in~\eqref{eq:copies} cannot be chosen after an arbitrary integer table has been supplied unless we restrict its denominators. To avoid that restriction, one occurrence of a list will be a disjoint union of products of graphs. The other occurrences respond to the chosen summand. This section proves the integer identity needed for that union.

\subsection{Why a product of different radices occurs}

For a count vector $g$, reserve one position of index $a$ as the initial position. Write the indices of the other positions, with repetitions, as $i_1,\ldots,i_d$. Thus
\[
 T^g=T_a \prod_{j=1}^d T_{i_j}.
\]
Choose $a$ so that $T_a$ is at least every $T_{i_j}$. At a position of index $i$ there will be three admissible ways to form a diagonal code together with a factor in the initial position. Denote their sizes by $r_{i0},r_{i1},r_{i2}$. They will be positive integers comparable to $T_i$. To realize a table entry we need a nonnegative integer combination
\begin{equation}\label{eq:radix}
 m_g=\sum_{\sigma\in\{0,1,2\}^d} c_\sigma
                    \prod_{j=1}^d r_{i_j,\sigma_j}.
\end{equation}
Repetition of an index does not oblige us to make the same selection at its two occurrences. The number of summands with multiplicity should be $O(T_a)$.

If all the $r_{ij}$ were even, the right side would be divisible by $2^d$. Our first option is odd. The other two must be multiples of prescribed powers of two. The construction below works with arbitrarily large such powers, fixed before the capacities. We first give an abstract expansion lemma. Its proof uses signed corrections inside a preassigned nonnegative sum. This permits different radices in the same product.

\subsection{Choosing coprime corrections}

Fix constants $\lambda_i>0$ and suppose that
\[
 r_{i0}=\lambda_i T_i
\]
is an odd integer. For $b=1,2$ fix a power of two $L_{ib}$ and a positive odd integer $a_{ib}$. We will use numbers
\begin{equation}\label{eq:digits}
 r_{ib}=a_{ib}r_{i0}+k_{ib},
 \qquad k_{ib}\ge1,\qquad L_{ib}\mid r_{ib}.
\end{equation}
The multipliers $a_{ib}$ will be chosen to place the ratios $r_{ib}/T_i$ inside open intervals. They do not depend on the actual values of the $T_i$.

\begin{lemma}\label{lem:corrections}
For any integer $H_0\ge1$ the corrections can be chosen to satisfy all three conditions below.
\begin{enumerate}
\item $H_0\le k_{i1}<H_0+2L_{i1}$, and each $k_{i1}$ is odd,
\item $\gcd(k_{i1},k_{j2})=1$ for all $i,j$,
\item all the corrections have a common upper bound depending only on $H_0$ and the prescribed $L_{ib}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take $k_{i1}$ in the class $-a_{i1}r_{i0}\bmod L_{i1}$, imposing oddness as well. These conditions agree because $a_{i1}r_{i0}$ is odd. The interval in the first assertion contains a suitable choice even for $L_{i1}=1$. Put $P=\prod_i k_{i1}$, an odd integer. For $k_{j2}$ impose
\[
 k_{j2}\equiv-a_{j2}r_{j0}\pmod{L_{j2}},
 \qquad
 k_{j2}\equiv1\pmod P .
\]
The moduli are relatively prime, so we can take $1\le k_{j2}\le P L_{j2}$. This proves all three assertions.
\end{proof}

\begin{lemma}[Signed adjustment]\label{lem:adjust}
Fix a nonempty list $i_1,\ldots,i_d$. Set
\[
 A=\prod_{j=1}^d k_{i_j,1},\qquad B=\prod_{j=1}^d k_{i_j,2}.
\]
For any positive integer $r$ and integer $m$, there are $u,v\in\Z$ with
\[
 Au+Bv\equiv m\pmod r,\qquad
 |u|\le r/A+B,\quad 0\le v<A .
\]
For any such $u,v$, the number $Au+Bv$ is an integral linear combination of the products on the right of~\eqref{eq:radix}, with every coefficient bounded in absolute value by
\[
 (1+a_{\max})^d (|u|+|v|),\qquad
 a_{\max}=\max_{i,b}a_{ib}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:corrections} the integers $A,B$ are coprime. Let $m'\in[0,r)$ be the residue of $m$ and choose $v\in[0,A)$ with $Bv\equiv m'\pmod A$. Set $u=(m'-Bv)/A$. This gives the stated bounds, including when $A=1$. Expand both products using
$k_{ib}=r_{ib}-a_{ib}r_{i0}$. Each expansion has sum of absolute coefficients at most $(1+a_{\max})^d$. Distinct choice strings may yield the same integer product. We keep them separate, so there is no loss from coincidences.
\end{proof}

\subsection{Making all coefficients nonnegative}

\begin{theorem}[Mixed expansion]\label{thm:mixed}
Fix the constants $\lambda_i,L_{ib},a_{ib}$ above, an integer $D\ge0$ and $0<\eta\le1$. For sufficiently large fixed $H_0$, take the corrections of Lemma~\ref{lem:corrections}. Whenever all $T_i$ are sufficiently large, for every $d\le D$, every list $i_1,\ldots,i_d$ and every $X\ge\max_j T_{i_j}$ with $X$ sufficiently large, every integer
\[
 m\ge\eta X\prod_{j=1}^d T_{i_j}
\]
is a nonnegative integer combination of the products in~\eqref{eq:radix}. If $m\le X\prod_j T_{i_j}$, the number of terms counted with multiplicity is $O(X)$, uniformly over these choices.
\end{theorem}

\begin{proof}
For an empty list the maximum is understood as zero. The assertion for $d=0$ uses $m$ copies of the empty product. Suppose $D\ge1$. Choose $C\ge1$ such that, for all sufficiently large $T_i$,
\begin{equation}\label{eq:digitbounds}
 C^{-1}T_i\le r_{ib}\le C T_i,\qquad b=0,1,2.
\end{equation}
We may fix $C$ before $H_0$, since for fixed $H_0$ the corrections are bounded and $r_{ib}/T_i\to a_{ib}\lambda_i$ for $b>0$. Put
\[
 \eta_*=\eta(2C)^{-D},\qquad
 \delta=\frac{\eta_*}{8(3C)^D}.
\]
We choose $H_0$ so large that
\begin{equation}\label{eq:radixchoose}
 (1+a_{\max})^D C/H_0<\delta/4.
\end{equation}
After that choice both $A$ and $B$ in Lemma~\ref{lem:adjust} are bounded by a fixed constant for all $d\le D$, while $A\ge H_0$ for $d>0$.

We construct the representation by induction, decreasing the tolerance $\eta$ by a factor $2C$ at each descent. More precisely, at dimension $d$ we permit any tolerance
\[
 \rho\ge\eta(2C)^{-(D-d)}.
\]
Assume $m\ge\rho X\prod_j T_{i_j}$ and $d>0$. Put $q=\lceil\delta X\rceil$. Take $q$ copies of every product indexed by a choice string of length $d$, and call their sum $W$. With $r=r_{i_1,0}$, apply Lemma~\ref{lem:adjust} to $m-W$. This gives a signed combination of value $Au+Bv$ with individual coefficients bounded by
\[
 (1+a_{\max})^D\left(CX/H_0+B+A\right)
 \ <\ \delta X/2
\]
for sufficiently large $X$, by~\eqref{eq:radixchoose}. Here we used $T_{i_1}\le X$, the reason for taking the largest scale as the initial position.

Adding the signed combination to the reserved copies gives a nonnegative combination of value $W'$ congruent to $m$ modulo $r$. All its coefficients are at most $2\delta X$ for sufficiently large $X$. Therefore
\[
 0\le W'\le 2\delta X(3C)^d\prod_j T_{i_j}
             \le \frac{\rho}{2}X\prod_j T_{i_j}.
\]
The integer $(m-W')/r$ is at least
\[
 \frac{\rho}{2C}X\prod_{j=2}^d T_{i_j}.
\]
Apply the induction hypothesis to this quotient on the shorter list and prepend $r=r_{i_1,0}$ to every product it gives. This completes the representation. All lower bounds on the scales can be fixed in advance because the number of stages and the upper bounds on all corrections are fixed.

Finally each degree-$d$ product is at least $C^{-d}\prod_j T_{i_j}$. Under the additional upper bound on $m$, the total number of terms is at most $C^d X$.
\end{proof}

The argument separates two jobs performed by the corrections. Making the first product $A$ large keeps the adjustable portion of the sum small. The second product $B$ supplies all residues modulo $A$. The constant amount reserved at the start, as a fraction of the initial scale, is what permits negative intermediate coefficients without ever having to subtract a graph.

\section{Fitting the arithmetic to the graph prices}\label{sec:fit}

We next choose all parameters for Theorem~\ref{thm:C}. The target table may vary while these parameters, except for the final corrections and multiplicities, stay fixed.

\subsection{Sharing one odd order}

Keep the unit options of Section~\ref{sec:rational}, with long periods and supplementary lists of length $N+1$. The low options of that section will be replaced. We need a finite number $r_0$ of directions for the unit options. We use only even-order pairs for those directions. In addition reserve
\begin{itemize}
\item one direction, indexed by $0$, for the odd alphabet of Lemma~\ref{lem:odd},
\item two directions $(i,1),(i,2)$ for each channel, built from even-order pairs at new primes.
\end{itemize}
All primes used for end points and relays remain distinct from all of these. We use one $L>0$ with $\cosh L>1/\eta$. The total number of directions is $r=r_0+1+2s$.

Let
\[
 B_0=(N+1)^2+2,\qquad h_i=B_0^{\,i-1}\quad(1\le i\le s).
\]
The powers $h_i$ allow us to recover the channel of each occurrence from the total in direction zero at the short schedules that we are prescribing. Specifically if integers $u_i$ satisfy $|u_i|<B_0$ and $\sum_i h_i u_i=0$, then all $u_i=0$. Reduce modulo $B_0$ at the first index and continue after division by $B_0$. We only use this assertion under its boundedness hypothesis.

Write $P_0,H_0'$ for the graphs of the odd pair raised to an even power $k$. We use the prime on $H_0'$ to distinguish the graph from the correction threshold $H_0$ of Section~\ref{sec:arithmetic}. For a positive integer $M$ to be fixed, set
\begin{equation}\label{eq:oddcenter}
 x=63^{k/2}2^{-M},\qquad y=63^{k/2}2^M .
\end{equation}
The two prices assigned to $P_0,H_0'$ at the center will be $x,y$. In channel $i$ we use the pair
\[
 P_{i0}=P_0^{h_i},\qquad H_{i0}=(H_0')^{h_i}
\]
with prices $\lambda_i=x^{h_i}$ and $y^{h_i}$. These are several powers of a \emph{single} direction. They must not be treated as independent coordinates in the simplex.

We give the order of parameter choice in detail. In a unit direction choose $x_j^*=\log K$ for an integer $K>e^L$, and take the powers large enough that each such direction uses budget
\begin{equation}\label{eq:budget}
 \frac{x_j^*+L}{\Delta_j}<\frac1{4r}.
\end{equation}
All the unit options now have fixed rational values before multiplying by copy counts. Let $D_*$ be a common positive integer ensuring that any multiple $T_i$ of $D_*$ gives positive integral multiplicities at least two in~\eqref{eq:copies} for all these options. Choose $M\ge1$ at least the exponent of two in $D_*$. Next choose the even integer $k$ so large that the center in~\eqref{eq:oddcenter} satisfies
\[
 x_0^*=\log(9^k/x)=\tfrac12 k\log(9/7)+M\log 2 > L,
 \qquad
 \frac{x_0^*+L}{k\log(9/7)}<\frac58 .
\]
These conditions are possible since $M$ has already been fixed. The chosen prices have product $63^k$, as required.

For each channel choose
\begin{equation}\label{eq:progression}
 D_i=\operatorname{lcm}(D_*,y^{h_i}),\qquad
 T_i=D_i(2z_i+1),\quad z_i\in\N .
\end{equation}
The exponent of two in $D_i$ is exactly $M h_i$. Consequently $T_i/y^{h_i}$ is an odd integer and
\begin{equation}\label{eq:oddproduct}
 r_{i0}=\lambda_i T_i=
 63^{kh_i}\,(T_i/y^{h_i})
\end{equation}
is an odd multiple of the order of $P_{i0}$. In particular the scale $T_i$ can be chosen without regard to the scales of the other channels.

\subsection{Two adjustable even orders}

Let $P_{ib},H_{ib}$ for $b=1,2$ be the powered graphs in the two private directions for channel $i$. Write $L_{ib}$ for their common order, a power of two. We choose the powers and odd integers $a_{ib}$ so that the desired price $a_{ib}\lambda_i$ for $P_{ib}$ is strictly inside a range with room for both interpolation and perturbation.

To see this explicitly, fix an unpowered pair of order $t$ and independent set sizes $a,b'$ as in Lemma~\ref{lem:even}. Put $\Delta=\log(t/(ab'))>0$. For its $v$th power, require a price for the first graph of the form
\[
 (t/b')^v e^{-\xi},\qquad
 L+1<\xi< v\Delta/(4r)-L-1 .
\]
The interval of such prices has length tending to infinity with $v$. Indeed its larger endpoint grows as $(t/b')^v e^{-L-1}$, and the ratio of the smaller to the larger endpoint tends to zero. Since $\lambda_i$ is already fixed, some odd multiple of it lies strictly inside this interval for large $v$. Use this power and this multiplier for the chosen private direction. Repeat independently in each private direction.

With these choices make the corrections of Theorem~\ref{thm:mixed} through degree $D=N$ and tolerance $\eta$. For all sufficiently large $T_i$ set the actual center price of $P_{ib}$ to be
\[
 t_{ib}=\frac{r_{ib}}{T_i}
      =a_{ib}\lambda_i+\frac{k_{ib}}{T_i}
 \qquad (b=1,2).
\]
The corrections are uniformly bounded. Thus the corresponding $\xi$ remains greater than $L$ and satisfies~\eqref{eq:budget} for large $T_i$. For $b=0$ put $t_{i0}=\lambda_i$ and $L_{i0}=63^{kh_i}$. In all three cases we have
\begin{equation}\label{eq:allr}
 \price(P_{ib})=t_{ib},\quad
 \price(H_{ib})=L_{ib}/t_{ib},\quad
 r_{ib}=T_i t_{ib}\in L_{ib}\Z_{>0}
\end{equation}
at the actual center.

All coordinate parameters are larger than $L$. The $r-1$ directions other than direction zero use less than $1/4$ of the simplex budget even after upward shifts by $L$, and direction zero uses less than $5/8$. Thus the entire cube required by Lemma~\ref{lem:detect} is available. The center for the unit options is unchanged, so no multiplicity used to choose $D_*$ must be recomputed.

\begin{remark}
The progression restriction is used to give every channel an odd option whose power records its identity. This is why an unrestricted assertion for all large integer capacities would need an additional argument. The two private directions alone allow the corrections in~\eqref{eq:digits} but do not remove the power-of-two obstruction to~\eqref{eq:radix}.
\end{remark}

\section{Exact code sizes with no rounding}\label{sec:exact}

We now prove Theorem~\ref{thm:C}. The unit options already describe which schedules must attain, independently of the desired smaller code sizes. We add a collection of options for the strict entries. These do not participate in any unit-option test.

\subsection{A three-way choice at a responding position}

At an occurrence of channel $i$ put three separate parts in the complete join, given by
\[
 \frac{r_{ib}}{L_{ib}}\,H_{ib},\qquad b=0,1,2 .
\]
The coefficients are positive integers by~\eqref{eq:allr}. Each part has center value $T_i$, and hence factor one. Its vector is $-h_i e_0$ when $b=0$, or $-e_{ib}$ otherwise. In the first case the power $h_i$ of the shared graph is a single choice of that part.

If the graph $P_{ib}$ occurs in a different position of the product, we can couple its letter with this responding part. The diagonal supplies $L_{ib}$ possible pairs of letters. Varying the copy label independently gives precisely $r_{ib}$ messages in this paired code. Its size is the product of the two center prices $t_{ib}$ and $T_i$.

\subsection{An initial position for each strict entry}

For every $g\in\calE\setminus S$ choose $a=a(g)$ among its channel indices with maximum capacity, with ties broken arbitrarily. There is at least one index since $0\in S$. Remove one occurrence of $a$ and put the remaining indices in a fixed list $i_1,\ldots,i_d$. Here $d=|g|-1$. Take the representation~\eqref{eq:radix} of $m_g$ from Theorem~\ref{thm:mixed}, with $X=T_a$. Introduce in channel $a$ a single new part
\begin{equation}\label{eq:initial}
 A_g=\sum_{\sigma\in\{0,1,2\}^d}
             c_\sigma\,\prod_{j=1}^d P_{i_j,\sigma_j},
\end{equation}
where the sum denotes disjoint union. Terms of coefficient zero are omitted. For $d=0$ this gives $m_g$ isolated letters. By~\eqref{eq:allr} and~\eqref{eq:radix}, the center value is
\begin{align}
 v(A_g)
 &=\sum_\sigma c_\sigma\prod_{j=1}^d t_{i_j,\sigma_j}
   =\frac{m_g}{\prod_{j=1}^d T_{i_j}}
   =T_a f_g,\qquad f_g=\frac{m_g}{T^g}<1 .
 \label{eq:initial-value}
\end{align}
The vector depends on the component. It is the sum of $h_{i_j}e_0$ for choices $\sigma_j=0$ and $e_{i_j,\sigma_j}$ for the others. The effective price rule~\eqref{eq:effectivecenter} applies with this vector, and the same factor $f_g$ in every component.

\begin{lemma}[Exact lower code]\label{lem:lower}
There is a code of size $m_g$ at schedule $g$.
\end{lemma}
\begin{proof}
Use $A_g$ in the designated position of channel $a$. For each component of~\eqref{eq:initial}, each of its $d$ factors can be coupled independently to a responding position of the indicated index using the indicated choice. This gives $\prod_j r_{i_j,\sigma_j}$ messages. Distinct components, including different copies of the same product, are distinguished already at the initial position. Hence their codes may be combined even though the responding parts depend on the component. The size of the combined code is~\eqref{eq:radix}.
\end{proof}

\subsection{No unrecorded exchanges on short schedules}

Call a position using~\eqref{eq:initial} an initial position. It requests one responding position for each factor of its selected component. An occurrence of channel $i$ with choice $b$ counts as a response of type $(i,b)$. We must verify that the vector conditions enforce the requested schedule even when many initial positions and many different lists occur in one word.

\begin{lemma}\label{lem:recover}
In every balanced word of length at most $N$, the multiset of responses agrees exactly with the multiset of requests, including the index $i$ for a request in the shared direction.
\end{lemma}

\begin{proof}
The unit options have zero entries in all directions used for the table. For $b=1,2$ the equality is the vanishing of the coordinate $(i,b)$. Let $u_i$ be the number of requests of type $(i,0)$ minus the number of responses of this type. The equation in direction zero is
\[
 \sum_i h_i u_i=0.
\]
There are at most $N$ initial positions, each requesting at most $N$ responses. There are at most $N$ responding positions. Hence $|u_i|\le N^2+N<B_0$. The bounded digit argument of Section~\ref{sec:fit} gives $u_i=0$ for all $i$. The assertion is also immediate for $N=0$.
\end{proof}

In particular the requested positions can be matched with actual responses by any bijection within types. No claim about the pairing of letters inside an arbitrary code is needed. What the lemma recovers is the decomposition of the schedule.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Use the unit options, responding parts and initial parts together in a complete join at each channel. At a schedule $n\in\calE$ any balanced word has a decomposition
\[
 n=u+g_1+\cdots+g_j
\]
where $u$ is the schedule of the unit positions and the $g_i$ are the count vectors of the initial positions with their requests. Lemma~\ref{lem:recover} accounts for all responses exactly once. By Lemma~\ref{lem:long} and the length of the supplementary lists, $u\in S$. Also $u\in\calE$ by downward closure. From~\eqref{eq:data3},
\[
 f(w)=\prod_{\ell=1}^j f_{g_\ell}\le f_n,
 \qquad f_n=m_n/T^n.
\]
Here $f_u=1$. Lemma~\ref{lem:detect} now gives $|C|\le f_n T^n=m_n$ for every code. For strict entries this bound is attained by Lemma~\ref{lem:lower}. For attaining entries use the unit-option codes.

Consider next any schedule, with no restriction on its length. Equality in the bound $|C|\le T^n$ forces every word to have zero vector and factor one. Thus no initial position can occur by~\eqref{eq:initial-value}. With no requests, every response has a negative entry and no positive entry on the table directions. There is no cancellation, so no response can occur either. This argument, unlike the digit argument, holds at arbitrary lengths. The full code must use unit options alone. The proof of Theorem~\ref{thm:B}, with the long lists, now gives exactly $S$ as the equality set. Equation~\eqref{eq:supply} gives the individual capacities from below, and the bounds on all products give multiplicativity.

It remains to check order. The unit options have total order $O(T_i)$ at channel $i$. The responding parts have orders $r_{ib}=O(T_i)$ by~\eqref{eq:digitbounds}. At the initial position the product graph in each term of~\eqref{eq:initial} has at most
\[
 \big(\max_{i,b} L_{ib}\big)^N
\]
vertices, a fixed constant. The sum of the coefficients is $O(T_a)$ by Theorem~\ref{thm:mixed}. There are only finitely many $g$ and the estimate applies whichever largest channel was selected. Padding by one universal vertex yields the asserted graphs. All fixed constants depend only on the presentation, the down-set and the floor.
\end{proof}

\subsection{The role of the hypotheses}

The progression in~\eqref{eq:progression} restricts the capacities while allowing every admissible integer entry within the table. For instance, in two channels take $S=\{0\}\cup\{(m,n):n\ge2\}$, and prescribe
\[
 \calE=\{(0,0),(1,0),(0,1),(1,1)\}.
\]
Write $m_{10}$ and $m_{01}$ for the two one-use counts. Choose them in the intervals $[T_i/3,T_i/2]$, with integer rounding inside the intervals. Then any integer in
\[
 [m_{10}m_{01},\,T_1T_2-1]
\]
is possible as $m_{11}$. Here $\eta=1/9$ suffices, there is no congruence condition on $m_{11}$, and neither $T_1$ nor $T_2$ is required to dominate the other by a fixed factor. The theorem gives the same infinite equality set throughout these choices. For this $S$ one can use $U=\{0\}$, $A=\{(0,2)\}$ and $M=\N^2$.

The linear bound on graph order is of optimal order in each $T_i$ separately. Indeed $|V(X_i)|\ge\Theta(X_i)=T_i$ follows from the trivial upper bound on the size of a set of words. We make no assertion about the best constant. The powers, residue corrections and copies used above can make that constant large.

There are two different reasons for the floor in~\eqref{eq:floor}. In the detector it allows one fixed family of prices to make every nonzero integral imbalance more expensive than the reciprocal of any specified fraction. In the expansion it makes room for the reserved copies used in a signed residue correction. Neither reason proves that a floor is necessary for some other construction.

\section{Scalar lengths and a uniform loss}\label{sec:scalar}

In a single channel, concatenation is the only restriction on the set of attaining lengths. We give the details of a direct construction that separates two different causes of failure at short lengths. The classification itself is already in~\cite[Theorem 7.1]{chen}. Here we also quantify the fraction of the target that may be lost \emph{simultaneously} at every missing length.

\subsection{Two prices on 63 letters}

Take the odd pair $P,H$ of Lemma~\ref{lem:odd} without powering. The price of $P$ can be any $x\in[7,9]$, with price $63/x$ for $H$. For $a,b\in\N$ this gives
\begin{equation}\label{eq:exactpair}
 \alpha(P^aH^b)=\min\{7^a9^b,9^a7^b\}.
\end{equation}
For the matching lower bound, use $\min(a,b)$ diagonal codes and then use independent sets of size seven on every remaining factor. For $a\ge b$ this gives $63^b 7^{a-b}$, and the other case follows by interchanging $a,b$.

For a first example let
\[
 X=P^2\join(8H).
\]
The order is $63^2+8\cdot63=4473$. Take $x=\sqrt[3]{504}$, which lies strictly between $7$ and $9$. The two parts have the same price
\[
 x^2=8\cdot 63/x.
\]
Lemma~\ref{lem:weighted} therefore gives $\alpha(X^n)\le x^{2n}$ at every length, regardless of the part patterns of the words. One use of $P^2$ and two uses of $8H$ give
\[
 63^2\cdot8^2=254016=x^6
\]
messages by pairing the factors. Thus $\Theta(X)=504^{2/3}$ and every multiple of three attains. Conversely $504=2^3\cdot3^2\cdot7$ shows that $504^{2n/3}$ is not an integer if $3\nmid n$. This numerical obstruction alone rules out all the other lengths. The example illustrates the question of Lavi and Sason. Smaller examples are given in~\cite[Section 10]{chen}.

\subsection{An integral capacity}

Let $S\subseteq\N$ be a nonzero additive submonoid, and let $D$ be a finite set of positive generators. Put $m=\max D$, $R=63\cdot8^{m-1}$. Form the complete join of the parts in this table.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Part & Graph & Exponent difference\\
\midrule
Responding & $(8R/63) H$ & $-1$\\
Initial, $k\in D$ & $(R/8^{k-1})P^{k-1}$ & $k-1$\\
\bottomrule
\end{tabular}
\end{center}
Every part has price $R$ at $x=8$, including the case $k=1$ of an edgeless part. A word of length $n$ with $c_k$ initial choices of type $k$ has total exponent difference
\[
 z=\sum_{k\in D}k c_k-n.
\]
A pattern with $z=0$ exists exactly when $n\in S$. In such a pattern all $P$ and $H$ factors pair off. Using the diagonal codes and the copy labels gives $R^n$ messages.

At the two endpoint prices, Lemma~\ref{lem:weighted} gives the two estimates
\[
 \sum_{w\in C}(8/7)^{z(w)}\le R^n,\qquad
 \sum_{w\in C}(8/9)^{z(w)}\le R^n .
\]
Take their convex combination with coefficients $119/254$ and $135/254$. The function
\[
 F(z)=\frac{119}{254}(8/7)^z+\frac{135}{254}(8/9)^z
\]
has $F(0)=1$ and $F(1)=F(-1)=128/127$. It is strictly convex as a sum of positive exponentials of nonconstant linear functions. Comparing successive secant slopes yields $F(z)\ge128/127$ for every nonzero integer $z$. We obtain the stability estimate
\[
 |C|+\frac{\#\{w\in C:z(w)\ne0\}}{127}\le R^n .
\]
In particular the capacity is $R$, and an attaining code uses only balanced words. Failure at a missing length persists despite integrality of the ideal count at every length.

For $D=\{3\}$ the integer capacity in this construction is $4032$. For $D=\{4,7\}$, the least representatives of the four residues modulo four are $0,21,14,7$ in order. The largest missing length is $17$. In particular both $4$ and $7$ attain but a longer length such as $17$ need not attain.

\subsection{Making the fraction at missing lengths small}

\begin{theorem}\label{thm:loss}
For every additive submonoid $S\subseteq\N$ and every $0<\epsilon<1$ there is a connected diameter-two graph of integer capacity $R$ with attaining lengths $S$ such that
\[
 \alpha(X^n)\le\epsilon R^n\qquad(n\notin S).
\]
\end{theorem}

\begin{proof}
If $S$ has a positive length, replace $P,H$ in the preceding construction by $P^h,H^h$, and replace $63,8$ throughout by $63^h,8^h$. The copy counts are integral and the same diagonal construction works. At the endpoints the contributions after averaging with equal coefficients are
\[
 \tfrac12\big((8/7)^{hz}+(8/9)^{hz}\big).
\]
This is one at $z=0$ and at least $\frac12(9/8)^h$ for every nonzero integer $z$, since $8/7>9/8$. Choose $h$ with the latter lower bound greater than $1/\epsilon$. At any missing length every word has nonzero difference.

For $S=\{0\}$ use the disjoint union
\[
 Y=63P+64H .
\]
A product $Y^j$ splits as a disjoint union indexed by the summand at each coordinate, including the copy index. At price $8$ the two groups have equal total value $504$, and the sum of the product prices is $1008^j$. By~\eqref{eq:exactpair}, conditional on a choice of the two groups with counts of difference $Z$, the optimal code size is at most its price times $(8/9)^{|Z|}$. Indeed the loss factor is $(7/8)^Z$ when $Z\ge0$ and $(8/9)^{-Z}$ otherwise. Thus
\[
 \frac{\alpha(Y^j)}{1008^j}\le \E(8/9)^{|Z_j|},
\]
where $Z_j$ is the sum of $j$ independent uniform signs. At even length $2l$, the patterns of difference zero already yield normalized size $\binom{2l}{l}/4^l$. This is at least $1/(2l+1)$ as the largest binomial probability, proving $\Theta(Y)=1008$.

The largest point mass of $Z_j$ tends to zero. At even length it is
\[
 \binom{2l}{l}/4^l=\prod_{i=1}^l(1-1/(2i))\to0
\]
by the divergence of the harmonic series. The odd-length probabilities are averages of their two predecessors. Since $\sum_{z\in\Z}(8/9)^{|z|}<\infty$, the displayed expectation tends to zero. Choose $h$ so it is below $\epsilon$ for every $j\ge h$. Then $X=Y^h$ has the asserted loss at every positive length and integer capacity $1008^h$. In either case use Lemma~\ref{lem:padding} if needed.
\end{proof}

\begin{remark}
There is a second short proof for $S=\{0\}$ using~\eqref{eq:path}. Take $P$ to be the strong power of the perpendicular graph on $63$ points. The clique number of a strong product is the product of the clique numbers, by projection to each factor and the Cartesian product construction. Thus $P$ has order $63^h$ and both its clique and independence numbers are $7^h$. The relay with $P$ and its complement has normalized size $(7/9)^h$ at every positive length. The disjoint union construction above gives a different phenomenon, with the normalized size tending to zero even for one fixed graph.
\end{remark}

\subsection{A common one-use optimum}

For finitely many nonzero monoids omitting one, take a common multiple $R$ of the capacities of the integral construction and enlarge all copy counts in each graph proportionately. In every graph, the responding part has independence number $8R/9$, whereas an initial part has independence number $R(7/8)^{k-1}\le7R/8$. Add one more part in complete join, the edgeless graph on $R-1$ letters. For $R>9$ this is the unique maximum independent set, since an independent set is contained in one part.

The new part has price $R-1$ at both endpoints. In the convex combination above, a word using that part $j$ times has contribution
\[
 \left(\frac{R}{R-1}\right)^j F(z)
\]
with the exponent difference $z$ taken on the other parts. This exceeds one whenever $j>0$, so these words cannot enter any attaining code. The earlier attaining codes remain available. By padding and identifying the new independent sets with the same labels, all graphs can have the same order, capacity and unique maximum one-use code while retaining their respective equality sets.

\section{Long first lengths on smaller alphabets}\label{sec:short}

In the construction indexed directly by a generator $k$, the number of vertices grows exponentially with $k$. We give a different bound in which the dependence on $k$ comes from writing the balance equations in binary. This argument needs only two simultaneous price assignments. Unlike the cube used for finite tables, the two assignments here need not detect every nonzero vector by a uniform gap.

\begin{theorem}\label{thm:small}
For every $k\ge2$ there is a connected graph of diameter two and integer capacity whose attaining lengths are exactly $k\N$, of order at most
\[
 \exp\big(O((\log k)^2)\big).
\]
The implied constant is absolute.
\end{theorem}

\subsection{Two simultaneous bounds in many dimensions}

For $d\ge3$, use the nonzero even-weight vectors of $\F_2^{2d+1}$, with $P_d$ joining distinct perpendicular vectors and $H_d$ its complement. For this construction put
\[
 q=2^d,\quad a_d=2d+1,\quad b_d=q-1,\quad t_d=q^2-1 .
\]
The alternating form is nonsingular as in Lemma~\ref{lem:odd}. The binary Gram representation and the vectors $\1+e_i$ give $\alpha(P_d)=a_d$. The nonzero vectors of a $d$-dimensional totally isotropic subspace give an independent set of size $b_d$ in $H_d$. Such a subspace is spanned, for instance, by the $d$ vectors $e_{2i-1}+e_{2i}$.

For the real bound let $A$ be the adjacency matrix of $H_d$. The row sum is $q^2/2$ and
\[
 A^2=(q^2/4)(I+\1\1\vt).
\]
Indeed the dot product with a nonzero vector is one on half the space, and two distinct nonzero vectors specify independent linear forms. The all-zero vector contributes to neither count. On the orthogonal complement of the constants the eigenvalues of $A$ are $\pm q/2$, while on the constants $I+2A/q$ has eigenvalue $1+q=t_d/b_d$. Consequently
\[
 I+2A/q\succeq \1\1\vt/b_d .
\]
To tensor these inequalities across different dimensions, observe that if $X\ge Y\ge0$ and $W\ge Z\ge0$, then the tensor product difference is $(X-Y)\otimes W+Y\otimes(W-Z)$. On a code the left product restricts to an identity matrix since each distinguished pair gives a zero factor. Testing on the constant vector proves the product upper bound with prices $b_d$.

As in Proposition~\ref{prop:simplex}, random cliques in the opposite graphs give the two assignments below, each admissible simultaneously over all $d$.
\[
\begin{array}{c|cc}
 &P_d&H_d\\ \hline
 \text{binary}&a_d&t_d/a_d\\
 \text{real}&t_d/b_d&b_d .
\end{array}
\]
The diagonal attains the product $t_d$ under either assignment. The ratio of the two prices for $P_d$ is
\[
 r_d=\frac{t_d}{a_d b_d}=\frac{2^d+1}{2d+1}.
\]

\subsection{Choosing multiplicatively independent ratios}

The next lemma is a special case of the primitive divisor principle of Zsigmondy~\cite{zsig}. We give the elementary argument needed for sufficiently large exponents, so no exceptional cases of that theorem are required.

\begin{lemma}\label{lem:primitive}
For every sufficiently large $n$ there is a prime $\ell$ for which the multiplicative order of $2$ modulo $\ell$ equals $n$.
\end{lemma}

\begin{proof}
Let $\mu$ be the M\"obius function, equal to zero on integers divisible by a prime square and to $(-1)^j$ on products of $j$ distinct primes. Consider
\[
 F_n=\prod_{d\mid n}(2^d-1)^{\mu(n/d)}.
\]
For an odd prime $\ell$ let $f$ be the order of $2$ modulo $\ell$. Its valuation in $F_n$ is zero unless $f\mid n$. Write $n=fm$ in the remaining case. For every $e\ge1$,
\[
 v_\ell(2^{fe}-1)=v_\ell(2^f-1)+v_\ell(e).
\]
For a factor of $e$ prime to $\ell$ the geometric sum giving the quotient is a unit at $\ell$. For a factor $\ell$, the binomial expansion of $(1+u)^\ell-1$ at $u$ divisible by $\ell$ has first term of valuation $1+v_\ell(u)$ and all later terms of larger valuation, since $\ell$ is odd. This proves the formula.

Summing with weights $\mu(m/e)$ over $e\mid m$ gives valuation $v_\ell(2^f-1)$ for $m=1$. For $m>1$ it gives one if $m$ is a power of $\ell$, and zero otherwise. Indeed write $v_\ell(e)=\sum_{j\ge1}\1_{\{\ell^j\mid e\}}$ and use $\sum_{a\mid b}\mu(a)=\1_{\{b=1\}}$, which follows by expanding over the distinct prime divisors. Thus $F_n$ is an odd integer, and in the absence of a prime of order $n$ it divides the product of the distinct prime divisors of $n$, hence $F_n\le n$.

On the other hand,
\[
 \log F_n=\varphi(n)\log2+O(1).
\]
Here $\sum_{d\mid n}d\mu(n/d)=n\prod_{\ell\mid n}(1-1/\ell)=\varphi(n)$ by inclusion-exclusion, and the total absolute error is bounded by $\sum_{d\ge1}|\log(1-2^{-d})|<\infty$. From the prime-power product one gets $\varphi(n)\ge\sqrt{n/2}$. Indeed $\ell^{a-1}(\ell-1)\ge\ell^{a/2}$ except for $\ell^a=2$, which costs the factor $1/\sqrt2$. This contradicts $F_n\le n$ for large $n$.
\end{proof}

Choose $d_1<d_2<\cdots$ to be consecutive sufficiently large integers congruent to one modulo three. Then $d_j=O(j)$ and $2d_j+1$ is composite, being a multiple of three greater than three. By the lemma there is a prime $\ell_j$ of order $2d_j$ for $2$. It divides $2^{d_j}+1$ since the unique element of order two modulo an odd prime is $-1$. Also $2d_j\mid\ell_j-1$, so $\ell_j>2d_j+1$ by compositeness. It divides none of the earlier numerators and none of the denominators up to the current index. Taking the largest index in a proposed relation now proves multiplicative independence of the $r_{d_j}$.

\subsection{Encoding the integer $k$}

For $D$ directions use these $d_j$, abbreviating their associated parameters by subscripts $j$. The geometric means of the binary and real prices of $P_j^2,H_j^2$ are respectively
\[
 L_j=a_j t_j/b_j,\qquad K_j=b_j t_j/a_j .
\]
For a column vector $v\in\Z^D$ take
\[
 U_v=\prod_j P_j^{2v_j^+}H_j^{2v_j^-},\qquad
 c_v=\prod_j L_j^{v_j^+}K_j^{v_j^-}.
\]
Use the part $(R/c_v)U_v$ for an integer $R$ making the multiplicity integral. Its two prices are $R\exp(\mp z(v))$, where
\[
 z(v)=\sum_j v_j\log r_{d_j}.
\]
For any complete join of such parts and any code $C$ of length $n$, averaging~\eqref{eq:weighted} at the two assignments gives
\[
 \sum_{w\in C}\cosh\left(z\left(\sum_i v_i(w)\right)\right)\le R^n .
\]
A code reaching $R^n$ therefore uses vector sum zero in every word by multiplicative independence. Conversely a pattern with zero sum attains the bound by diagonal pairing.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Write
\[
 k=\sum_{i=0}^{l} c_i2^i,\qquad c_i\in\{1,2\}.
\]
Starting with $k$, subtract one when odd and two when even, then halve. Repeat until zero. This gives the expression with $l=O(\log k)$. Introduce a count $x_i$ for each $i$, and another count $y_i$ when $c_i=2$. Use as balance conditions
\[
 x_{i+1}=2x_i\quad(0\le i<l),\qquad
 y_i=x_i\quad(c_i=2).
\]
Each column of the coefficient matrix is an option $v$ in the preceding construction. Equal columns still have different option labels. The nonnegative integer solutions have $x_i=2^i x_0$ and total count $kx_0$, and every multiple of $k$ gives such a solution. The code at $k$ certifies that $R$ is the capacity, and the test at all lengths proves exactly the desired equality set.

There are $D=O(\log k)$ rows, with entries of absolute value at most two. Take $R$ to be twice the product over $j$ of the squared reduced numerators of $L_j$ and $K_j$. Each $R/c_v$ is an integer at least two. The logarithms of all the numerators and denominators of $L_j,K_j$ are $O(d_j)$, and the same holds for $\log t_j$. Hence
\[
 \log R=O(D^2),\qquad
 \log\big((R/c_v)|V(U_v)|\big)=O(D^2).
\]
There are $O(\log k)$ parts, proving the order estimate. The factor two ensures a distinguished pair, so padding to diameter two costs at most one further vertex.
\end{proof}

This estimate is uniform in $k$. It concerns a different parameter from the linear bounds at fixed $S$, where the hidden constant in the order may itself depend on every generator.

\section{Exact denominators for optimal projective packings}\label{sec:packing}

A consequence of the proof can be formulated without partial words or price variation. Consider the projective packing parameter introduced by Roberson~\cite{roberson}, also studied in~\cite{gdl}. A real projective packing of a graph $G$ in dimension $d\ge1$ is a family of orthogonal projections $(S_x)_{x\in V(G)}$ on $\R^d$ such that $S_x S_y=0$ whenever $x,y$ are adjacent. Its value is
\[
 \frac1d\sum_{x\in V(G)}\rank S_x.
\]
An independent set gives such a packing by using dimension one and its indicator function. We ask how much arithmetic is needed to reach the largest value. The denominator of a rational packing in given orthonormal coordinates is the least positive integer $L$ for which all $LS_x$ have integer entries.

Take finitely many relay pairs $(J_i,B_i)$ as in Corollary~\ref{cor:distinct}. In this section we omit the primes on the parameters $p_i,t_i,b_i$, so $b_i=4p_i^2$ and $t_i$ is a power of two. For nonnegative integers $m_i,n_i$ put
\[
 G=\prod_i J_i^{m_i} B_i^{n_i},\qquad
 T=\prod_i t_i^{m_i+n_i},\qquad
 I=\{i:m_i>0,\ n_i=0\}.
\]

\begin{theorem}\label{thm:packing}
The maximum real projective packing value of $G$ is $T$, equal to $\Theta(G)$. For rational packings of value $T$ the denominator $L$ necessarily satisfies
\[
 \prod_{i\in I}p_i^2\ \mid\ L .
\]
There is a rational packing of value $T$ with denominator dividing $\prod_{i\in I}4p_i^2$. In particular the smallest possible odd part is exactly $\prod_{i\in I}p_i^2$, independent of the positive multiplicities of the unpaired relays.
\end{theorem}

\begin{proof}
The capacity bound follows from Proposition~\ref{prop:simplex}. Its reverse follows from the path and diagonal codes for repeated products. More precisely, for $G^h$ the product of these codes has size at least
\[
 T^h\prod_{i\in I}\frac{\alpha(P_i)b_i}{t_i},
\]
with the empty product equal to one. Taking $h$-th roots proves the claim.

To bound a packing, repeat the proof of Lemma~\ref{lem:cover}, regarding the packing space as an additional factor. At each $J_i$ take the random diagonal clique, and at each $B_i$ use the random clique of size $b_i$ on its $P_i$ position and the letter projections of Lemma~\ref{lem:even} on its $H_i$ position. For a surviving vertex $x$, tensor $S_x$ with all its letter projections. Two distinct surviving vertices are either adjacent or distinguished by some $H_i$ position, so the new projections are mutually orthogonal. If the packing dimension is $d$, the ambient dimension after tensoring is
\[
 D_0=d\prod_i b_i^{n_i}.
\]
Each surviving vertex contributes rank $\rank S_x$, with survival probability
\[
 \prod_i t_i^{-m_i}(b_i/t_i)^{n_i}
 =\frac{D_0}{dT}.
\]
Averaging the sum of the ranks gives the asserted upper bound. At value $T$ the projections therefore sum to the identity for every supported choice of cliques.

Fix $i\in I$. Keep every clique choice except the diagonal in one $J_i$ position fixed. As in Theorem~\ref{thm:unused}, sum the surviving tensor projections by letter $(u,v)$ in that position, leaving it unrestricted. Denote the sums by $R_{uv}$. Each is a projection, adjacent labels give orthogonal ranges, and every diagonal sum is the identity. In particular Lemma~\ref{lem:resolve} applies. For at least one $v$ the projection
\[
 C_v=\frac{b_i}{t_i}\sum_u R_{uv}
\]
is nonzero. No $H_i$ projection was used and every other $H$ projection has denominator prime to $p_i$. If $p_i^2\nmid L$, then $p_i R_{uv}$ has entries in $\Z_{(p_i)}$ for all $u,v$. Since $p_i^2\mid b_i$ and $p_i\nmid t_i$, the entries of $C_v$ are in $p_i\Z_{(p_i)}$, which contradicts idempotence as in Theorem~\ref{thm:prime}. Distinctness of the primes proves the lower divisibility assertion.

It remains to avoid repeated denominator factors in a power. Fix $i\in I$ and abbreviate its data by $J,P,b,t,m$. Use the paths
\[
 (x_0,x_1),\ldots,(x_{m-1},x_m)
\]
with $x_m$ in a fixed $b$-clique of $P$ and all previous entries free. Give each path the rank-one projection $z_{x_0}z_{x_0}\vt$ of Lemma~\ref{lem:even}. Give all other vertices projection zero. If two distinct such paths are adjacent in $J^m$, their starting vertices must be adjacent in $P$. Indeed if they agree or are distinguished in $P$, the first difference propagates to the terminal clique just as in Proposition~\ref{prop:relay}. Thus adjacent paths have orthogonal projections. The $t^m b$ paths in dimension $b$ give value $t^m$, with denominator dividing $b$.

For every other index use the scalar indicator of a full code from~\eqref{eq:closedpath}, or the unit packing if both exponents are zero. Tensoring these packings gives the claimed value and denominator. Two adjacent vertices of a strong product are adjacent in at least one position, so the edge orthogonality is preserved.
\end{proof}

\begin{corollary}
With the notation above, $\alpha(G)=\Theta(G)$ if and only if $I$ is empty.
\end{corollary}

\begin{proof}
For $I$ empty the construction gives a scalar code of size $T$. If $I$ is nonempty the divisibility assertion rules out the denominator one of any scalar indicator packing of value $T$.
\end{proof}

The denominator detects which auxiliary channels are missing. For example, take three distinct primes and the product $J_1^a J_2^b J_3^c B_2$ with $a,b,c$ positive. The least odd part is $p_1^2p_3^2$. Increasing any of the displayed exponents cannot change it. A single factor $B_1$ removes exactly $p_1^2$ from this minimum. This calculation gives an arithmetic version of the activation rule even when a classical code is too small to attain.

\section{Further questions}

Theorem~\ref{thm:A} leaves two different classification questions. Does every semilinear monoid in three or more coordinates occur? Proposition~\ref{prop:outside} gives a concrete case beyond the construction of Theorem~\ref{thm:B}. Conversely, can the equality set of a finite list satisfying~\eqref{eq:mult} fail to be semilinear? In one coordinate concatenation alone forces finite generation. The path example shows why this reasoning no longer works in two.

There is a related arithmetic question for Theorem~\ref{thm:C}. The lower bound on the normalized counts permits a uniform choice of the separating prices, and the progressions allow one set of rational prices to support all the integer adjustments. It would be useful to determine the exact restrictions on independent integer capacities when these two conveniences are removed. Even the case of two channels with an infinite set of indecomposable attaining schedules would distinguish a general solution from scalar interpolation.

\end{document}